\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,margin=1.15in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Binary list decoding with overlapping windows and Hasse derivatives},
  pdfauthor={Qian Peng and Peiwei Wu}
}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\DeclareMathOperator{\arctanh}{arctanh}
\DeclareMathOperator{\Li}{Li}
\DeclareMathOperator{\ord}{ord}
\newcommand{\F}{\mathbb{F}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\entropy}{\mathsf{H}}
\newcommand{\dd}{\,\mathrm{d}}
\title{Binary list decoding with overlapping windows\\and Hasse derivatives}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{December 31, 2026}

\begin{document}
\maketitle

\begin{abstract}
For every rational $0<p<1/2$, we construct binary linear codes that
exceed the Blokh--Zyablov bound $B(p)$ and admit deterministic
polynomial-time exact list decoding from $\lfloor pn\rfloor$ errors
at every sufficiently large length $n$. With $h$ denoting binary
entropy and $\delta=1-2p$, the rate $R(p)$, defined by the liminf
over lengths, satisfies
$R(p)>B(p)+p h'(p)\delta^2/2^{26}$. As $p$ then tends to one half,
$R(p)/\delta^3\to 1/(3\ln 2)$, twice the leading coefficient of $B$.
The list size depends only on $p$. Generator construction, encoding
and decoding each take at most $F(p)(1+n)^c$ bit operations for a
computable $F$ and an absolute $c$.

We project Hamming balls onto overlapping windows of consecutive
levels. Binary linear projections preserve additive relations.
For each fixed set within a specified size bound, a random projection
into $d$ scalar coordinates typically splits its image into $O(d)$
groups with independent Hasse derivative spaces within each group.
We expose one random shift at a time along nested affine subspaces.
We then select a single map that works for every ball and prefix.
The growth of the Hilbert function on the remaining solutions
determines the interpolation multiplicity. For general binary
injections a separate sampling
argument increases the guaranteed additive term to $p h'(p)\delta^2/3200$.
\end{abstract}

\section{Introduction}\label{sec:intro}

Suppose that the average error fraction across binary blocks of equal
length is at most $0.10$. Either at least $30\%$ of the blocks have
error fraction at most $0.14$, or at least $75\%$ have error fraction
at most $0.16$. Indeed, if both tests failed, the average would exceed
\[
 0.70\cdot 0.14+0.25\cdot(0.16-0.14)=0.103.
\]
Failure of the first test alone would give a lower bound of only
$0.70\cdot0.14=0.098$.

The larger ball can contain more completions of a block. Its higher
agreement requirement gives the outer decoder more information with
which to distinguish them. We project each ball onto a window of
consecutive levels and group candidates so their Hasse conditions
share an interpolation budget. We recover the first level, shift
the window and repeat. For a linear encoder a single map must control
the dependencies in these projections for every received block.

\subsection{The two rate guarantees}

Write $h=h_2$ for binary entropy, so that
$h(a)=-a\log_2 a-(1-a)\log_2(1-a)$ with $0\log_2 0=0$.
On $[0,1/2]$ put $C(a)=1-h(a)$ and let $u=C^{-1}$.
We use $\ln$ for the natural logarithm. Set
\[
 \delta=1-2p,\qquad H=h'(p)=\log_2\frac{1-p}{p},\qquad D=pH .
\]
For generalized concatenation \cite{BZ74,BZ76}, we use the
Blokh--Zyablov bound in the integral form of \cite{GR09},
\begin{equation}\label{eq:bz}
 B(p)=\int_0^{C(p)}\left(1-\frac{p}{u(x)}\right)\dd x
     =\int_p^{1/2}\left(1-\frac pa\right)h'(a)\dd a .
\end{equation}
The substitution $x=C(a)$ reverses the integration limits.
For either family $K_n$ counts the message bits at length $n$.
We take the length limit first at fixed rational $p$, then let
$p$ approach one half through rationals. The input convention is
a reduced fraction for $p$ and binary integers throughout.

\begin{theorem}[Binary linear codes]\label{thm:main}
There is a uniform deterministic algorithm which, given a rational
$0<p<1/2$ and any sufficiently large $n$ depending on $p$, constructs
a binary $K_n\times n$ matrix $G_n$ of full row rank. The encoder is
$m\mapsto mG_n$ on all of $\F_2^{K_n}$. For every $y\in\F_2^n$ the
decoder returns exactly
\[
 \{m\in\F_2^{K_n}:d_{\mathrm H}(mG_n,y)\le\lfloor pn\rfloor\},
\]
where $d_{\mathrm H}$ is Hamming distance. The list size is bounded in
terms of $p$ alone. Construction, encoding and decoding each take at most
$F(p)(1+n)^c$ bit operations for a computable $F$ and an absolute $c$.
The rate $R(p)=\liminf_{n\to\infty}K_n/n$ of this family satisfies
\begin{equation}\label{eq:linear-gain}
 R(p)>B(p)+\frac{D\delta^2}{2^{26}},\qquad
 \lim_{\delta\downarrow0}\frac{R((1-\delta)/2)}{\delta^3}
       =\frac{1}{3\ln 2}.
\end{equation}
The limit is through rational parameters.
\end{theorem}

Allowing general binary injections increases the guaranteed additive
term. The same rational parameter convention applies to both families.

\begin{theorem}[General binary encoders]\label{thm:general}
For the same range of $p$ and lengths there are injective binary
encoders with the same exact decoding, list size and time guarantees
and rate $R_{\mathrm{gen}}(p)=\liminf_{n\to\infty}K_n/n$ satisfying
\begin{equation}\label{eq:gain}
 R_{\mathrm{gen}}(p)> B(p)+\frac{D\delta^2}{3200}
        > (1+p/800)B(p).
\end{equation}
The same family meets the general-encoder targets in
Table~\ref{tab:rates} and satisfies
\begin{equation}\label{eq:high}
 \begin{aligned}
 R_{\mathrm{gen}}((1-\delta)/2)&>0.35\delta^3 &&(0<\delta\le 2^{-24}),\\
 \lim_{\delta\downarrow0}\frac{R_{\mathrm{gen}}((1-\delta)/2)}{\delta^3}
     &=\frac{1}{3\ln 2}.
 \end{aligned}
\end{equation}
\end{theorem}

\begin{table}[htbp]
\centering
\setlength{\belowcaptionskip}{4pt}
\caption{Strict lower bounds for the two families. The linear column
rounds the right side of the rate inequality in \eqref{eq:linear-gain}
down to twelve decimal places. The general column uses separate
windows at different thresholds.}
\label{tab:rates}
\small
\begin{tabular}{@{}cccc@{}}
\toprule
$p$ & Enclosure of $B(p)$ & $R(p)$ & $R_{\mathrm{gen}}(p)$\\
\midrule
$1/10$ & $[0.252405594055,0.252405594056]$ & $0.252405597078$ & $0.25272$\\
$1/5$  & $[0.080802996522,0.080802996523]$ & $0.080802998668$ & $0.08116$\\
$1/4$  & $[0.042255279093,0.042255279094]$ & $0.042255280569$ & $0.04258$\\
\bottomrule
\end{tabular}
\end{table}

Both limits are twice the leading coefficient of $B$. The upper bound
used to prove equality comes from the widths and rates of our own
designs. It places no restriction on other binary codes. All constants
depending on $p$, including the required length, can be very large.

\subsection{Why linear projections need a separate argument}

At the start of a level let $x$ be the number of unknown input bits
per binary output bit. The ordinary small-list test works up to a
radius close to $u(x)$. To use a larger ball we project onto a window
of width $w_*$ and allow roughly $2^{\lambda w_* B_0}$ projected
symbols in a block of $B_0$ bits. A positive exponent $\lambda$
reduces the required inner capacity from $x$ to $x-\lambda w_*$.
We can afford a larger exponent when the outer decoder demands
agreement on more blocks. Near $p=1/2$, $\lambda$ can approach $1/2$.

For a fixed center, prefix and pass, a uniform injection gives a
uniform set of distinct projected symbols conditional on its size.
A binary linear map preserves every relation among its inputs.
For instance the images
of $0,u_1,u_2,u_1+u_2$ always sum to zero. Exposing a map on a
hyperplane leaves just one random shift on the other half. This
suffices to bound the expected number of points at which a low-degree
separator fails. To obtain a tail bound, we exhibit nested cuts on
which many failures must recur and expose the map in reverse order.
The choice of a test set from the exposed half alone is central to
this argument.

Products of separators give independent Hasse derivative spaces
within each group. For the linear table their degrees can be very
large, so we choose among several interpolation degrees according
to the growth of the surviving solution space. The general table
uses fixed degrees. In both cases one terminal degree measures progress.
At auxiliary places, parity equations using powers of Frobenius give
bounded lists and preserve binary linearity. Folded polynomial
evaluation recovers the free symbols from these lists.

\subsection{Relation to earlier work}

Guruswami and Rudra introduced folded Reed--Solomon list decoding
\cite{GR08}. With multilevel concatenation they obtained explicit
binary linear codes approaching the Blokh--Zyablov curve with
polynomial lists and polynomial-time decoding for fixed slack
\cite{GR09}. They asked how far explicit codes with polynomial-time
decoding could improve on that curve \cite[Section~VI]{GR09}.

The distinction between existence and efficient decoding matters
even for linear concatenation. A folded Reed--Solomon outer code
with independent random linear inner maps can approach binary
list-decoding capacity with polynomial lists \cite{GR10}.
For random Gallager low-density parity-check codes, Silas
\cite[Theorem~1.1 and Corollary~1.2]{Silas26} gives subexponential
decoding with constant lists at a fixed gap to capacity, with high
probability over the code. Our polynomial-time guarantees retain
cubic dependence on $\delta$ at high noise.

The Information Theory Collaboration gives constant local and final
lists below its fixed-depth small-list benchmark
\cite[Theorem~5]{ITC26}. Its multithreshold functional exceeds $B$
at every radius and is asymptotic to one quarter of capacity at high
noise \cite[Theorems~10 and~11]{ITC26}. The combinatorial construction
already selects a nested binary linear inner map deterministically
\cite[Theorem~12(1)]{ITC26}.

The obstacle in the polynomial-time reduction is that one outer
code at each level must support an entire mesh of passes. Each
pass requires recovery from arbitrary lists, with an agreement
threshold tied to a list bound that can grow as a power of the
alphabet size \cite[Theorem~12(2) and Section~VII, item~1]{ITC26}.
Jeronimo \cite[Theorems~1.1 and~4.1]{Jer26} gives deterministic
near-linear-time recovery at agreement $R+\epsilon$ for a fixed
rate $R$, gap $\epsilon$ and input bound $\ell$, with alphabet size
polynomial in $\ell+1$ for fixed gap. This result does not require
the code to be linear. Choosing a code separately
for each such triple gives no simultaneous guarantee for the same
encoded data. Here the lists arise by projecting balls through a
single inner map. Their algebraic structure lets us handle overlapping
windows and bound the final list independently of length. Attaining
the larger functional and meeting the arbitrary-list premise remain
open in this approach.

Alrabiah, Goyal and Guruswami prune low-dimensional $K(X)$-spaces
of Reed--Solomon messages when the evaluation points are pairwise
nonconjugate over $K$ and have comparable, sufficiently large degrees
\cite[Theorem~5.3]{AGG26}. Each interpolation step retains earlier
relations \cite[Lemmas~6.11, 6.15 and Theorem~6.18]{AGG26}.
For one-point algebraic geometry codes, Xing, Yuan and Zhu
\cite[Lemmas~4.5--4.6 and Theorem~4.7]{XYZ26} shrink a monomial span
using one received symbol at each place. Here many labels can occur
at a place. We intersect their local modules with the surviving
space and bound the total cost of a group by a single dimension.

The grid rank bound also follows from generalized Hamming weights
\cite{HP98,BD18}. We give both the connection and a direct entropy
proof. The fixed-degree growth argument draws on Petridis
\cite{Petridis} and Lecouvey \cite[Theorem~4.2]{Lec11}.
We prove the recovery statements used here directly.

Section~\ref{sec:design} states a finite design rule.
Sections~\ref{sec:linear-rates} and~\ref{sec:rates} derive the two
rate guarantees from it. Sections~\ref{sec:table} and~\ref{sec:general-table}
construct the respective inner maps. The interpolation, recovery
and length arguments in Sections~\ref{sec:interp}--\ref{sec:assembly}
apply to both.

\section{A finite design rule}\label{sec:design}

A level has width $w>0$ in input bits per binary output bit and a
pole rate $0<R<1$. The latter bounds the order of a pole divided by
the number of blocks. We use $R$ without an argument for this local
parameter. The widths sum to at most one. Decoding proceeds from
first to last. The sum of widths from the current level to the end
is denoted by $x$. Initial levels use $q=2^b$ with $b$ even and at
least $26$. An optional suffix uses $q'=q^j$ with $j$ a positive
integer. The respective genus allowances are
\[
 \gamma_q=\frac{2}{\sqrt q-1},\qquad
 \gamma_{\mathrm{s}}=\frac{2}{(1-1/\sqrt q)\sqrt{q'}} .
\]
We use $[z]_+=(z)_+=\max(z,0)$.

\begin{definition}\label{def:passes}
A pass $(a,v)$ tests a binary ball of relative radius $0<a<1/2$
and requires agreement on at least a fraction $0<v\le1$ of the
blocks. A \emph{small-list pass} uses the current level alone and
requires $C(a)>x$ and $v>R$. For this pass set $P=R$.

A \emph{joint pass} uses a window of consecutive initial levels
starting at the current level. Write $w_*$ for its width and $P$
for an upper bound on all its pole rates. Require
\begin{equation}\label{eq:capacity}
 C(a)>x-\lambda w_*,\qquad v/P\le\sqrt q .
\end{equation}
Choose one of the following rules for all joint passes of the design.
The parameters of individual passes can vary.
\begin{itemize}
\item For a binary linear map, require an integer $e\ge1$ with
\begin{equation}\label{eq:linear-pass}
 128\cdot 2^e\le v/P,\qquad \lambda=e/b .
\end{equation}
\item For a general injection require $0<\lambda\le\Lambda_b(v,P)$,
where
\begin{equation}\label{eq:lambda}
 \Lambda_b(v,P)=
 \begin{cases}
 \dfrac1b\log_2\dfrac{v/P-1}{1.01}, & v>2.01P,\\
 0, & v\le 2.01P .
 \end{cases}
\end{equation}
\end{itemize}
In either case $v>R$ and $\lambda<1/2$ for every joint pass.
\end{definition}

We take the radii, thresholds, caps and exponents to be rational
in the finite search. Constants for a fixed design can depend on
these data and the working rate. In the two theorems the algorithm
selects both from $p$ alone.

\begin{proposition}[Design rule]\label{prop:rule}
Take finitely many levels with rational data. A level is active if
$R>\gamma$, where $\gamma=\gamma_q$ initially and
$\gamma=\gamma_{\mathrm{s}}$ on the suffix. Fix all other levels to
zero, retaining their widths. At each active level choose finitely
many valid passes and put
\[
 a_*(z)=\max\bigl(\{a:(a,v)\text{ is a chosen pass with }v\le z\}
                    \cup\{0\}\bigr).
\]
Suppose that at every active level
\begin{equation}\label{eq:quantile}
 \int_0^1 a_*(z)\dd z>p .
\end{equation}
For every target strictly below $\sum w(R-\gamma)_+$, a family with
rate above that target has the list and time guarantees of
Theorem~\ref{thm:main}. Under \eqref{eq:linear-pass} the family has a
binary linear encoder and a constructible full row rank generator.
\end{proposition}

Write $e_{(1)}\le\cdots\le e_{(N)}$ for the sorted block error
fractions. If a pass fails and $v\le i/N$, fewer than $vN\le i$
entries are at most $a$, so $e_{(i)}>a$. If every pass fails,
$e_{(i)}\ge a_*(z)$ throughout $((i-1)/N,i/N]$. Integrating bounds
the mean error from below by the left side of \eqref{eq:quantile}.
The strict margin absorbs padding. Lists may include arbitrary
completions at later fixed levels. The proof of
Proposition~\ref{prop:rule} concludes in Section~\ref{sec:assembly}.

For example, the two thresholds in the introduction are feasible at
one level under the general rule. Take $x=0.37$, $R=0.29$, $b=26$
and a window of width $0.30$ with cap $P=0.30$. The small pass uses
$C(0.14)>0.37$. For the joint pass,
$\Lambda_{26}(0.75,0.30)>0.02$ and
$C(0.16)>0.364=0.37-0.02\cdot0.30$.
Here $v/P=2.5$, far below the minimum $256$ for the linear rule.

\subsection{Passing from integrals to finite designs}\label{sec:finite}

The remaining width $x$ decreases as we decode. For the tangent
estimate, give the small pass radius $a=u(x)$ and agreement $R$.
A joint pass at agreement $v>R$
ending at remaining width $x_0<x$ can use the limiting radius
\begin{equation}\label{eq:tangent}
 c=u\bigl(x-\lambda(x-x_0)\bigr)
       \ge a+\frac{\lambda(x-x_0)}{h'(a)} .
\end{equation}
This is the tangent inequality for the convex decreasing inverse $u$,
whose derivative at $x>0$ in the interior is $-1/h'(a)$. The
high-noise calculations also use smaller radii. For a single joint
threshold the limiting conditions are
\begin{equation}\label{eq:two}
 \begin{gathered}
 C(a)\ge x,\quad C(c)\ge x-\lambda(x-x_0),\quad c\ge a,\\
 a(1-R)+(1-v)(c-a)\ge p .
 \end{gathered}
\end{equation}
With several thresholds replace $(1-v)(c-a)$ by the integral over
$z$ of the largest available increment $c-a$ with $v\le z$, using
zero if none is available. An ordinary suffix uses only the small
pass with $R=1-p/u(x)$.

Fix a target strictly below the planned integral. Its margin allows
for the suffix genus cost, discretization and rational approximation,
in that order. First
choose the suffix extension degree $j$, if needed, so the integral
of $(R-\gamma)_+$ still exceeds the target. Use every discontinuity
and prescribed window end as a partition boundary. Sample each level
at its largest $x$ using the formula of the piece we are entering.
Thus a shared boundary is sampled only once. A window ends just
before the level entering at its terminal boundary. Omit increments
of zero width. Bounded piecewise continuity gives a finite sum
strictly above the target on a sufficiently fine partition.

No level starts at $x=0$. A planned value $R=0$ at the opposite
endpoint of a high-noise plan gives an inactive sample. All inactive
levels retain their widths in the capacity and window calculations.
They carry zero symbols and receive positive rational pole bounds
below both their genus allowance and every incident cap.

At each active sample let $R_{\mathrm{plan}}$ denote the planned
pole rate. Choose a slightly lower rate $R'$ and a small-pass
threshold $v_{\mathrm{small}}$ with
$\gamma<R'<v_{\mathrm{small}}<R_{\mathrm{plan}}$. The area in
\eqref{eq:quantile} increases by $a(R_{\mathrm{plan}}-v_{\mathrm{small}})>0$,
since positive increments start above $R_{\mathrm{plan}}$. The rate
sum can still exceed the target. Keep any finite menu of increments.
For a continuous nondecreasing menu use lower sums on a rational
mesh, omitting zero increments. Finitely many positive margins
suffice for these choices.

Lower the radii slightly while preserving their order and the strict
quantile inequalities. This makes the capacity inequalities strict.
Now perturb the shared boundaries, rates and
radii to rationals within the remaining margins. The total planned
width is strictly below one. Keep the prescribed rational $v,P$ and
the integer $e$ fixed wherever a ratio constraint can be tight.
For the general rule approximate each positive exponent from below
by a rational strictly less than $\Lambda_b(v,P)$.

The search interleaves enumeration of rational designs with successive
refinements of the strict comparisons, so equality in a failed test
cannot delay other candidates. The weak ratio tests in
\eqref{eq:capacity} and \eqref{eq:linear-pass} are exact rational
comparisons. The strict subcase of \eqref{eq:lambda} just described
suffices. Section~\ref{sec:checks} supplies rational enclosures of
logarithms and \eqref{eq:bz}. The search need never recover the
breakpoints of a continuous plan.

\section{Rates for binary linear encoders}\label{sec:linear-rates}

In this section and the next we assume Proposition~\ref{prop:rule}.
Set $k=\lfloor\log_2(1/\delta)\rfloor$, so
$2^{-k-1}<\delta\le 2^{-k}$. We first calculate the gain from one
joint pass at each initial level. A different choice near $1/2$
determines the leading coefficient.

\subsection{A single joint threshold at every radius}\label{sec:linear-all}

To afford a joint test on half the blocks at every radius, we set
\[
 \begin{gathered}
 P=\delta/512,\qquad v=1/2,\qquad b=2(k+24),\qquad e=k+1,\\
 \lambda=e/b,\qquad L=(1-v)\lambda=\frac{k+1}{4(k+24)} .
 \end{gathered}
\]
The inequalities for the joint pass follow from
\[
 128\cdot2^e\le 256/\delta=v/P<2^{k+9}<\sqrt q .
\]
Also $1/96\le L<1/4$ and
$\gamma_q/\delta<4/(2^{24}-1)<2^{-21}$.
Since $P<\delta$, we have $p/(1-P)<1/2$. Put
\[
 x(t)=C\bigl(p/(1-t)\bigr),\qquad x_0=x(P),\qquad W=x(0)-x_0 .
\]
Each joint pass ends at $x_0$. Over $x_0\le x\le C(p)$ set
\begin{equation}\label{eq:plan}
 a=u(x),\qquad t=1-p/a,\qquad R=t+\frac{L(x-x_0)}{a h'(a)} .
\end{equation}
Here $0\le t\le P$ and $x=x(t)$. Since $h'$ decreases,
\[
 x-x_0\le h'(a)\bigl(p/(1-P)-a\bigr),\qquad
 R\le t+L\frac{P-t}{1-P}\le P .
\]
Thus all levels in the window respect its cap. Take $c$ from
\eqref{eq:tangent}. The increment $(1-v)(c-a)$ is at least
$L(x-x_0)/h'(a)$, exactly what is needed in \eqref{eq:two}.
At the window end the increment is zero. On $[0,x_0]$ use the
ordinary suffix.

Before paying for the suffix, the improvement over \eqref{eq:bz}
is at least
\begin{equation}\label{eq:common-gain}
 L\int_0^P\frac{x(t)-x_0}{1-t}\dd t-\gamma_q W .
\end{equation}
Indeed, $-x'(t)=p h'(p/(1-t))/(1-t)^2$, whence
$-x'(t)/(a h'(a))=1/(1-t)$. Charging the genus allowance on the
whole initial interval is valid even if some levels are fixed to
zero. The bound $h'(p/(1-s))\le H$ gives $W\le DP/(1-P)$.
For the opposite direction concavity of $\ln(1+z)$ gives
\[
 h'(p/(1-s))=\log_2(1+(\delta-s)/p)\ge (1-s/\delta)H .
\]
Reversing the order of integration yields
\begin{equation}\label{eq:gain-integral}
 \begin{aligned}
 \int_0^P\frac{x(t)-x_0}{1-t}\dd t
 &=\int_0^P(-x'(s))\left(\int_0^s\frac{\dd t}{1-t}\right)\dd s\\
 &\ge D\int_0^P s(1-s/\delta)\dd s .
 \end{aligned}
\end{equation}
For $P=\delta/512$ the last line is at least
$D(1-1/512)P^2/2$. Hence \eqref{eq:common-gain} exceeds
\begin{equation}\label{eq:linear-margin}
 DP^2\left(\frac{1-1/512}{192}-
            \frac{512}{2^{21}(1-1/512)}\right)
   >\frac{DP^2}{256}=\frac{D\delta^2}{2^{26}} .
\end{equation}
In units of $D\delta^2$, the gap between the two explicit bounds in
\eqref{eq:linear-margin} is
\[
 \frac{52609}{13168369729536}.
\]
Increase $j$ so that $\gamma_{\mathrm{s}}x_0$ costs less than one
third of this surplus in rate. The remaining slack allows the
approximations of Section~\ref{sec:finite} and the losses in the
construction.

\subsection{Using the whole remaining window at high noise}\label{sec:linear-high}

For $k\ge32$ put $r_0=\lceil\log_2 k\rceil$ and take
\[
 \begin{gathered}
 P=\delta,\quad v=1/k,\quad e=k-r_0-7,\quad b=2(k+r_0+8),\\
 \lambda=e/b,\qquad d_0=v+(1-v)\sqrt{1-\lambda}.
 \end{gathered}
\]
We have $r_0\le k/2$ since $2^{k/2-1}\ge k$ for $k\ge32$
by induction. Thus $e\ge1$, and
\[
 128\cdot 2^e=2^{k-r_0}\le v/P<2^{k+1}<\sqrt q,\qquad
 \frac{\gamma_q}{\delta}<\frac4{256k-1}<\frac1{32k}.
\]
By the mean-square inequality,
$1/2\le d_0^2\le 1-(1-v)\lambda$.

Use no suffix. Parameterize the remaining width by $0\le t\le1/d_0$
and set
\[
 \begin{gathered}
 x=\frac{\delta^2t^2}{2\ln 2},\qquad R=\delta(1-d_0t),\\
 a=\frac{1-\delta t}{2},\qquad
 c=\frac{1-\delta t\sqrt{1-\lambda}}{2}.
 \end{gathered}
\]
The total width is below one, both radii are positive and $R\le P<v$.
A joint pass uses all remaining levels. Integrating
$\arctanh y\ge y$ gives
\[
 C((1-y)/2)=\frac1{\ln 2}\int_0^y\arctanh z\dd z
             \ge\frac{y^2}{2\ln 2}\qquad (0\le y<1).
\]
Thus $C(a)\ge x$ and $C(c)\ge(1-\lambda)x$. Moreover,
\[
 va+(1-v)c-Ra=\frac{1-\delta t d_0}2-Ra
              \ge\frac{1-\delta t d_0-R}2=p.
\]
This verifies \eqref{eq:two} even where $x>C(p)$ and $a<p$.

The positive part of $R-\gamma_q$ ends at
$t=(1-\gamma_q/\delta)/d_0$. Integrating against
$\dd x=\delta^2t\dd t/\ln 2$ gives
\[
 \int (R-\gamma_q)_+\dd x
   =\frac{\delta^3(1-\gamma_q/\delta)^3}{6\ln 2\,d_0^2}.
\]
A strictly smaller target is therefore
\begin{equation}\label{eq:linear-high}
 T_{\mathrm{lin}}(p)=
 \frac{(1-1/k)\delta^3(1-1/(32k))^3}
      {6\ln 2\,\bigl(1-(1-1/k)\lambda\bigr)} .
\end{equation}
As $k\to\infty$, $r_0/k\to0$ and $\lambda\to1/2$, so
$T_{\mathrm{lin}}(p)/\delta^3\to1/(3\ln 2)$.

For comparison, the substitution $z=1-2a$ in \eqref{eq:bz} gives
\begin{equation}\label{eq:bz-high}
 (\ln 2)B(p)=\int_0^\delta(\delta-z)
          \frac{\arctanh z}{1-z}\dd z\sim\frac{\delta^3}{6},
\end{equation}
since $\arctanh z/(1-z)=z+O(z^2)$ near zero. In fact
$T_{\mathrm{lin}}(p)>B(p)$ throughout $k\ge32$. To see this, use
$\lambda\ge(k/2-7)/(3k+16)\ge9/112$ and
$\arctanh z\le z/(1-\delta^2)$ on the integration interval.
After division by $\delta^3/(6\ln 2)$, a lower bound for the target
exceeds an upper bound for $B$ by the rational comparison
\[
 \frac{(31/32)(1-1/1024)^3}{1-(31/32)(9/112)}
 >
 \frac{1}{(1-2^{-32})(1-2^{-64})}.
\]

The linear family must clear the target in \eqref{eq:linear-gain}
and, when $k\ge32$, also \eqref{eq:linear-high}. The larger applicable
target has a witnessing design. We search for one design and a
rational working rate above upper enclosures of every applicable
target and below its sum. Refining the enclosures in parallel avoids
deciding which target is larger. Counting the transmitted bits in
Section~\ref{sec:assembly} will give the matching upper estimate.

\section{Rates for general binary encoders}\label{sec:rates}

With general injections we can average the available exponent over
the agreement threshold. For $0<P\le1/4$, substituting $v=P(1+s)$
in \eqref{eq:lambda} gives
\begin{equation}\label{eq:average}
 I(P)=b\int_0^1\Lambda_b(v,P)\dd v
     =\frac{(1-P)\ln((1-P)/(1.01P))-(1-2.01P)}{\ln 2}.
\end{equation}
Indeed, the positive part starts at $s=1.01$ and ends at $1/P-1$.
In each application of this integral $1/P<\sqrt q$, so
$0\le\Lambda_b<1/2$.

\subsection{A uniform gain at every radius}\label{sec:all}

To compare the average gain with the genus cost uniformly in $p$, set
\[
 \begin{gathered}
 k=\lfloor\log_2(1/\delta)\rfloor,\qquad P=\delta/4,\qquad b=28+2k,\\
 A=C(p),\qquad x_0=C\bigl(p/(1-P)\bigr),\qquad W=A-x_0 .
 \end{gathered}
\]
Use \eqref{eq:plan} with $L=I(P)/b$. For every positive
$\Lambda_b(v,P)$, take the corresponding limiting joint pass down
to $x_0$. Since $L<1/2<1-P$, the same cap calculation gives $R\le P$.
At quantile $v$ the available increment is at least
$\Lambda_b(v,P)(x-x_0)/h'(a)$ by \eqref{eq:tangent}. Each positive
increment has threshold above $R$. Integrating over $v$ gives the
required contribution $L(x-x_0)/h'(a)$. Use the ordinary suffix on
$[0,x_0]$.

The inequality $\delta>2^{-k-1}$ gives
$\gamma_q<\delta/4095$. We also have $L>1/64$. For $k=0$ the
integrand decreases with $P$, so \eqref{eq:average} gives
\[
 L\ge\frac{I(1/4)}{28}
 =\frac{(3/4)\ln(300/101)-199/400}{28\ln 2}>\frac1{64}.
\]
For $k\ge1$ and $v\ge1/2$ we have $(v/P-1)/1.01\ge 2^k$, giving
$L\ge k/(2b)>1/64$.

Apply \eqref{eq:common-gain} and \eqref{eq:gain-integral} with
$P=\delta/4$. The last integral in \eqref{eq:gain-integral},
including its factor $D$, is $5DP^2/12$.
As $\delta=4P$ and $1-P\ge3/4$, the gain exceeds
\[
 DP^2\left(\frac5{768}-\frac{16}{3\cdot4095}\right)
      >\frac{DP^2}{200}=\frac{D\delta^2}{3200}.
\]
This proves the first inequality of \eqref{eq:gain} after the finite
approximation. For the second, $1-p/a\le\delta$ and convexity of $h'$
on $[p,1/2]$ gives the chord bound $h'(a)\le H(1-2a)/\delta$.
Integration gives $B(p)\le H\delta^2/4$, strictly since $1-p/a<\delta$
in the interior. Hence $D\delta^2/3200>pB(p)/800$.

\subsection{Three intermediate radii}\label{sec:intermediate}

A long window gives a large width in \eqref{eq:capacity} but may have
a high pole cap. We therefore choose its endpoint separately at each
threshold. For each radius in Table~\ref{tab:rates} use $b=26$ and
$x(t)=C(p/(1-t))$ on $0\le t\le9/25$ as the joint region. Define
\[
 \begin{gathered}
 t_j=j/1000,\qquad x_j=x(t_j),\qquad a_j=p/(1-t_j),\\
 U(t)=\frac{17}{2000}(1-25t/9)^2+\frac1{4000}.
 \end{gathered}
\]
The endpoints are $x_{10k}$ for $1\le k\le36$, with caps
$P_k=k/100+U(k/100)$. The function $t+U(t)$ is increasing.
In cell $j=0,\ldots,359$ take $R=t+z_j$, rounding $z_j$ down as
specified below. Write $\mathcal K_j=\{k\in\{1,\ldots,36\}:10k>j+1\}$
for the eligible window indices. For $1\le i\le191$ put
\[
 \begin{aligned}
 \lambda_{ik}&=\Lambda_{26}(i/192,P_k),\\
 M_{ij}&=\max\bigl(\{0\}\cup
   \{\lambda_{ik}(x_{j+1}-x_{10k}): k\in\mathcal K_j\}\bigr).
 \end{aligned}
\]
In exact real arithmetic we may take $z_j$ as large as
\begin{equation}\label{eq:cells}
 \min\left\{U(t_{j+1}),
       \frac{\displaystyle\sum_{i=1}^{191} M_{ij}}
 {192\,a_{j+1}h'(a_j)}\right\}.
\end{equation}
The first term enforces the cap even on intervening cells, since
$U$ decreases and $t+U(t)$ increases. A positive maximizing term in
bin $i$ has $i/192>2.01P_k$ and $1/P_k<100<\sqrt q$. Its pass supplies
the relative increment
$(c-a)/a\ge M_{ij}/(a_{j+1}h'(a_j))$
throughout $[i/192,(i+1)/192)$ by \eqref{eq:tangent}, since
$x(t)\ge x_{j+1}$ and $a h'(a)\le a_{j+1}h'(a_j)$.
Integration pays for $z_j$ even if the maximizing windows vary
nonmonotonically. Bin zero contributes no increment. The small
pass supplies the baseline above $R$. Subdivision preserves the
bounds. The last cell has no eligible window and $z_{359}=0$.
An ordinary suffix follows.

We round each cell downward in units of $2^{-112}$. For each bin
maximize the products of lower endpoints for $\Lambda_{26}$ and
the width difference, retaining both factors' precision and the
zero option. Use the maximizing window only for a positive product.
These lower products can replace $M_{ij}$ in the preceding argument.
Divide their sum by an upper bound for the positive denominator,
round down and take the minimum with the lower endpoint for $U$.
Table~\ref{tab:cert} encloses both the gain over $B(p)$ and the
limiting certificate
\begin{equation}\label{eq:certificate}
 B(p)+\sum_{j=0}^{359}z_j(x_j-x_{j+1})-\frac{2}{8191}(x_0-x_{360}).
\end{equation}
Here the grid starts at $x_0=C(p)$. The last term charges the entire
initial region for the genus loss. The strict targets in
Table~\ref{tab:rates} leave room for all finite approximation losses.

\begin{table}[htbp]
\centering
\setlength{\belowcaptionskip}{4pt}
\caption{Outward enclosures for the choice of windows in \eqref{eq:cells}.}
\label{tab:cert}
\small
\begin{tabular}{@{}ccc@{}}
\toprule
$p$ & Gain over $B(p)$ & Total in \eqref{eq:certificate}\\
\midrule
$1/10$ & $[0.000319320768,0.000319320769]$ & $[0.252724914824,0.252724914825]$\\
$1/5$  & $[0.000364554302,0.000364554303]$ & $[0.081167550824,0.081167550825]$\\
$1/4$  & $[0.000331268396,0.000331268397]$ & $[0.042586547489,0.042586547490]$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{High noise}\label{sec:high}

Let $k=\lfloor\log_2(1/\delta)\rfloor\ge24$ and put
\[
 \begin{gathered}
 c_1=10+\lfloor\log_2(k/24)\rfloor,\qquad b=2(k+c_1),\qquad P=\delta,\\
 l(v)=\Lambda_b(v,\delta),\qquad
 d_0=\int_0^1\sqrt{1-l(v)}\dd v .
 \end{gathered}
\]
Then $1/\sqrt2\le d_0\le1$ and $d_0^2\le1-I(\delta)/b$ by
Cauchy--Schwarz. Use no ordinary suffix. Parameterize the remaining
width and pole rate by
\[
 x=\frac{\delta^2t^2}{2\ln 2},\qquad 0\le t\le 1/d_0,\qquad
 R=\delta(1-d_0t).
\]
The total width is less than one. This choice permits $x>C(p)$, where
the small radius can be below $p$. The extra error forced by failure
of the larger balls compensates for that deficit.

For each $t>0$ in this interval we use the small radius
$a=(1-\delta t)/2$ and, wherever $l(v)>0$, the joint radius
\[
 c(v)=\frac{1-\delta t\sqrt{1-l(v)}}2
\]
on the entire remaining width. Integrating
$\arctanh(y)/\ln 2\ge y/\ln 2$ gives
$C((1-y)/2)\ge y^2/(2\ln 2)$, so $C(a)\ge x$ and
$C(c(v))\ge x(1-l(v))$. These are the two limiting capacity conditions.
Each positive increment occurs at $v>R$. Extending $c(v)$ by $a$ where
$l(v)=0$, the quantile integral upon failure is at least
\[
 \int_0^1 c(v)\dd v-Ra
 =\frac{1-\delta t d_0}{2}-Ra
 \ge\frac{1-\delta t d_0-R}{2}=p ,
\]
since $a\le1/2$. Section~\ref{sec:finite} supplies strict slack.

Integrate $(R-\gamma_q)_+$ against $\dd x=\delta^2t\dd t/\ln 2$,
fixing levels with no positive contribution. The upper endpoint of
the positive part in $t$ is $(1-\gamma_q/\delta)/d_0$, so the limiting
lower bound is
\begin{equation}\label{eq:highcert}
 \frac{\delta^3(1-\gamma_q/\delta)^3}{6\ln 2\,d_0^2}
 \ \ge\ \frac{\delta^3(1-4/(2^{c_1}-1))^3}
 {6\ln 2\,(1-I(\delta)/b)} .
\end{equation}
Here $\gamma_q/\delta<4/(2^{c_1}-1)<1/250$. From
\eqref{eq:average}, using $(1-\delta)\ln(1-\delta)\ge-\delta$,
\[
 I(\delta)\ge k-k2^{-k}-\frac{1+\ln(1.01)}{\ln 2}>k-\frac32 ,
\]
because $k2^{-k}\le24\cdot 2^{-24}$ and
$(1+\ln(1.01))/\ln 2+24\cdot 2^{-24}<3/2$.
For $x\ge1$, $\lfloor\log_2 x\rfloor\le x-1$ since $2^i\ge i+1$ for every
nonnegative integer $i$. Thus $c_1\le10+(k-24)/24$ and
\[
 \frac{I(\delta)}b\ge\frac{k-3/2}{25k/12+18}\ge\frac{45}{136}.
\]
Even after multiplication by $1-1/k^2$, the coefficient on the right
of \eqref{eq:highcert} exceeds $0.35$. Indeed, a lower bound is
\[
 (1-1/24^2)\frac{(249/250)^3}{6\ln 2\,(1-45/136)}>0.35 .
\]
Our strict target is the right side of \eqref{eq:highcert} multiplied
by $1-1/k^2$.
As $k\to\infty$, $c_1\to\infty$, $c_1/k\to0$ and $I(\delta)/b\to1/2$.
This gives the lower estimates in \eqref{eq:high}. For the general
family use the same simultaneous search as in
Section~\ref{sec:linear-high}, now with \eqref{eq:gain}, the
applicable numerical target in Table~\ref{tab:rates} and the
high-noise target just obtained.

\section{Binary linear maps for projected balls}\label{sec:table}

Both rate calculations require one inner map that works for every
center, prefix and chosen pass. We first construct the linear map.

A block has $B_0$ binary output bits. A level over $\F_q$ has $s=wB_0/b$
entries, with the analogous convention for $q'$. All divisibilities below are
enforced by taking $B_0$ a sufficiently large multiple of one integer. For
each active level reserve $r$ parity entries, a fixed arbitrarily small positive
rational fraction of $s$. In a window write $d=w_*B_0/b$ for the number of
scalar entries. At a small-list pass take just the current level, $d=s$. All
these dimensions grow linearly in the auxiliary parameter $B_0$. Eventually
we use only a finite set of such block lengths, independent of $n$.

An inner table is an injection from the product of the level alphabets
(including the parity coordinates) to $\{0,1\}^{B_0}$. A prefix fixes
the labels of the earlier levels. For a given center and pass, keep all
completions of this prefix whose images lie in the indicated ball.
Project to the prescribed window and remove repetitions. We will group these
points so that their derivative constraints share
a single dimension bound.

For a nonnegative integer $j$ write $v_j(Y)$ for the column of \emph{formal}
monomials in $d$ variables of total degree at most $j$. The order-$m$ jet
space $U_z(j,m)$ is the span of the coefficient columns of $Z^\nu$ in
$v_j(z+Z)$ for $|\nu|<m$. These are Hasse derivatives, valid also in
characteristic two. If $j\ge m-1$ these columns are independent by
translation of polynomials. For $m-1\le i\le j$ the projection to
degrees at most $i$ maps $U_z(j,m)$ isomorphically onto $U_z(i,m)$.
In particular, the coefficient indexed by $\nu$ is the column
$[Z^\nu]v_j(z+Z)$, where $|\nu|$ is the sum of the entries of the
multi-index. No reduction modulo field equations is made in this
column.

For $Z\subseteq\F_q^d$ let $H_j(Z)$ be the rank of $v_j$ on $Z$. Scan the
monomials in graded order compatible with multiplication, retaining
independent evaluations. The exponents retained form a down-set $\mathcal D$
since any discarded relation can be multiplied. The field equations put it in
$\{0,\ldots,q-1\}^d$. It has size $|Z|$ by interpolation on the finite grid.
Exactly $H_j(Z)$ of its exponents have degree at most $j$.

\subsection{A rank bound for a single test}\label{sec:box}

The following bound needs only a box inside the down-set. For any
integer $1\le A<q$,
\begin{equation}\label{eq:box}
 H_{Ad}(Z)\ge |Z|\left(\frac{A+1}{q}\right)^d .
\end{equation}
Indeed, couple uniform points of $\{0,\ldots,A\}^d$ and
$\{0,\ldots,q-1\}^d$ by the same independent uniform quantiles
coordinate by coordinate. The first point is coordinatewise smaller
and belongs to $\mathcal D$ whenever the second does. The first box
lies in total degree at most $Ad$, proving \eqref{eq:box}.

For a joint pass under \eqref{eq:linear-pass} set $A=2^{e+3}<q$.
Given an indexed family $\mathcal P$ of points in $\F_q^d$, reject
$z$ if $v_{Ad}(z)$ belongs to the sum of $U_y(Ad,d)$ over
$y\in\mathcal P$. Otherwise accept it. By duality, acceptance
gives a polynomial of degree at most $Ad$ nonzero at $z$ and
vanishing to order at least $d$ at every $y\in\mathcal P$.
Here vanishing to order $d$ means that every Taylor coefficient of
total degree below $d$ is zero.

The set of rejected points has value rank at degree $Ad$ at most
$|\mathcal P|\binom{2d-1}{d}\le|\mathcal P|4^d$. Applying
\eqref{eq:box} shows that its density in $\F_q^d$ is at most
\begin{equation}\label{eq:rejection}
 |\mathcal P|\left(\frac{4}{A+1}\right)^d
       \le |\mathcal P|\,2^{-(e+1)d}.
\end{equation}
No assumption on the distribution of $\mathcal P$ is needed, and
repetitions are allowed.

\subsection{Linear images of a fixed set}\label{sec:image}

Fix a pass and its $q,e$ and positive rational ratio $d/B_0$, with
$B_0\ge2$. Before sampling the map fix $Y\subseteq\F_2^{B_0}$ of
size at most $2^{ed}$. Identify $\F_q^d$ with a binary vector space
in a fixed basis. For a map
$\phi\colon\F_2^{B_0}\to\F_q^d$ put
\begin{equation}\label{eq:linear-degrees}
 m=d\,2^{B_0-2},\qquad t=(4A+1)m .
\end{equation}
Call $Z\subseteq Y$ \emph{separable} if for each $z\in Z$ there
exists a polynomial of degree at most $4Am$ nonzero at $\phi(z)$
and vanishing to order at least $m$ at every $\phi(y)$ with
$y\in Z\setminus\{z\}$. This property passes to subsets. Singletons
are separable and a pair with equal images is not.
In the lemma $Z$ denotes one group of indexed inputs. The bound is
uniform over the individual failure probabilities for fixed $Y$.
Simultaneous control of the sets needed by the decoder comes later.
The empty set has the empty partition.

\begin{lemma}[Linear images]\label{lem:linear-image}
For every fixed $C_0>0$ and all sufficiently large admissible $B_0$,
a uniform binary linear map $\phi$ has the following property with
probability at least $1-2^{-C_0B_0}$, uniformly in the fixed choice
of $Y$. The set $Y$ partitions into $O(d)$ separable groups. Within
each such group the spaces
\[
 U_{\phi(z)}(lt,lm),\qquad z\in Z ,
\]
are in direct sum for every positive integer $l$.
\end{lemma}

\begin{proof}
First consider a separable group. Raise a separator for $z$ to
the power $l$ and multiply by arbitrary polynomials of degree below
$lm$. Its power is a unit in the Taylor ring at $\phi(z)$ truncated
at order $lm$. Thus the products realize arbitrary jets there and
zero jets at all the other points. Their degrees are at most
$4Aml+lm-1=lt-1$. Surjectivity onto these jet data is equivalent
to independence of the coefficient columns.

It remains to find large separable subsets. We must select the
points used to test one half of a cut without using the random shift
on that half. We may work with a uniform affine map, since translating
all images translates the separator variables and preserves success.
Assume $Y$ is nonempty.

\smallskip
\noindent\emph{Selecting a subset using only the exposed half.}
Write $g(X)$ for the maximum size of a separable subset of
$X\subseteq Y$, including $g(\varnothing)=0$. Restriction of a
separable set proves monotonicity and subadditivity under unions.
Choose a fixed positive integer $K_0$ with
$K_0d/2>(C_0+1)B_0$ and put
\[
 J=2e+1,\qquad \beta=2^{-2K_0-30},\qquad
 \alpha_j=\beta^{J+1-j}\quad(0\le j\le J).
\]
Suppose some nonempty $X$ satisfies $g(X)\le\alpha_0|X|$.
For each $j$ let $S_j$ be the maximum size of a subset with
$g(X)\le\alpha_j|X|$. Since $S_0\ge1$ and $S_J\le 2^{ed}$,
some $j<J$ satisfies
\begin{equation}\label{eq:scale}
 S=S_j,\qquad S_{j+1}\le 2^{d/2}S .
\end{equation}
Otherwise the growth over $J$ steps would exceed $2^{ed}$.
Choose $C_*$ attaining $S$. A singleton is separable, so
$S\ge1/\alpha_j\ge1/\beta$. The set $C_*$ and the index $j$ may
depend on the whole map.

For an affine subspace $H_*$ choose a largest subset
$D_{H_*}\subseteq Y\cap H_*$ with
$g(D_{H_*})\le\alpha_{j+1}|D_{H_*}|$, allowing the empty set and
breaking ties by a fixed order. For fixed $j$ the choice uses only
$\phi$ on $H_*$. It satisfies
\begin{equation}\label{eq:omit}
 |D_{H_*}|\le 2^{d/2}S,\qquad
 |(C_*\cap H_*)\setminus D_{H_*}|\le\beta S .
\end{equation}
The first bound follows from \eqref{eq:scale}. If the difference
on the right had size at least $\beta S$, adjoining it would
increase $g$ by at most $g(C_*)\le\alpha_j S$, at most
$\alpha_{j+1}$ times the number added. This would give a larger
qualifying subset. This argument lets us detect the influence of
$C_*$ without conditioning the map on $C_*$.

\smallskip
\noindent\emph{Many cuts force many rejections.}
Fix the failing map. In an affine subspace $W$ with
$U=C_*\cap W$ of size at least $4^{-K_0}S$, choose a uniform
affine binary functional on the full domain, including the constant
functionals. On a proper split of $W$ let $H_*$ be its zero half.
Test every index $z\in Y\cap(W\setminus H_*)$ by
\eqref{eq:rejection} with point $\phi(z)$ and family
$\phi(D_{H_*})$. A constant restriction to $W$ makes no tests.

For $y\in U$ call it an omission if $y$ is in the zero half of a
proper split and outside $D_{H_*}$. For $z\in U$ count a rejection
only when it is tested and rejected. By \eqref{eq:omit} the average
omission probability in $U$ is at most $\beta S/|U|\le2^{-30}$.
If the average rejection probability were at most $1/1024$, Markov's
inequality would give a subset $Z\subseteq U$ of size greater than
$|U|/2$ on which both probabilities are at most $1/32$, since
$32(2^{-30}+1/1024)<1/2$.

For distinct $y,z\in Z$ the functional takes the values $0,1$
respectively with probability $1/4$. Indeed its two evaluations
are independent uniform bits, as the augmented vectors $(y,1)$ and
$(z,1)$ are independent. This event implies a proper split. Hence
\[
 \Pr\bigl(y\in D_{H_*},\ z\text{ is tested and accepted}\bigr)
       \ge 1/4-2/32\ge1/8 .
\]
For a given $z\in Z$, multiply one separator from the acceptance
test for each functional on which $z$ is tested and accepted.
At most $2^{B_0}$ of the $2^{B_0+1}$ functionals take value one at
$z$. For each other $y\in Z$ at least $2^{B_0-2}$ factors vanish to
order $d$ at $\phi(y)$. Orders add under multiplication. The product
is nonzero at $\phi(z)$, has degree at most $2^{B_0}Ad=4Am$ and has
order at least $m$ at every competing image. This makes $Z$ separable,
contradicting
\[
 g(C_*)\le\alpha_j S<4^{-K_0}S/2\le |U|/2<|Z| .
\]

The expected rejected fraction of $U$ therefore exceeds $1/1024$.
Since the fraction is bounded by one, with probability at least
$1/2048$ it is at least $1/2048$. The number of zeros in $U$ has
mean $|U|/2$ and variance $|U|/4$ by pairwise independence.
As $|U|\ge4^{-K_0}/\beta=2^{30}$, the chance of fewer than $|U|/4$
zeros is at most $4/|U|$ by Chebyshev's inequality. With probability
at least $1/4096$ the split is proper, the zero half retains at least
$|U|/4$ members of $C_*$, and the number of rejected indices in
$Y\cap(W\setminus H_*)$ is at least
\begin{equation}\label{eq:flag-count}
 c_0 S,\qquad c_0=4^{-K_0}/2048 .
\end{equation}

Starting with the whole domain we retain the zero half at each of
$K_0$ independent cuts. After $i$ successes at least $4^{-i}S$
members of $C_*$ remain, so the preceding estimate applies again.
For each failing map, with probability at least $4096^{-K_0}$ over
the cuts, every split is proper and satisfies the first inequality
of \eqref{eq:omit} and the count \eqref{eq:flag-count} for the same
$j,S$.

\smallskip
\noindent\emph{Revealing the map in reverse.}
Round the witness size up to a power of two $S'$, so $S\le S'<2S$.
We now fix the sequence of cuts independently of the map, discarding
improper sequences. For fixed trial values $j,S'$, let $N_{\mathrm{rej}}$
count rejections among all indices of $Y\cap(W\setminus H_*)$.
At each cut we test only
\[
 |D_{H_*}|\le 2^{d/2}S',\qquad N_{\mathrm{rej}}\ge c_0 S'/2 .
\]
The preceding successes imply these inequalities for some $j,S'$.
In estimating their probability we condition on neither failure
nor the witness $C_*$.

Reveal the affine map from the innermost space outwards. Given the
restriction to the zero half, extending an affine basis by one point
of the parent leaves one free image, uniform on $\F_q^d$, since
all choices have equally many completions. The outer images share
this shift. Each is marginally uniform, and the test family
$\phi(D_{H_*})$ is already fixed. If the size test passes, linearity
of expectation and \eqref{eq:rejection} bound the conditional mean
of $N_{\mathrm{rej}}$ by
\[
 |Y|\,2^{d/2}S'\,2^{-(e+1)d}\le S'2^{-d/2}.
\]
By Markov's inequality the conditional probability of passing both
tests is at most $2\cdot 2^{-d/2}/c_0$, also valid if the size test
fails. All inner tests are measurable under this conditioning.
Iteration gives the $K_0$th power of the bound for each fixed
sequence.

We average over the cuts and take a union bound only over the $J$
indices $j$ and the $1+ed$ powers of two from $1$ through $2^{ed}$.
Dividing by the lower bound $4096^{-K_0}$ for a failing map shows
that the probability of some nonempty $X$ with $g(X)\le\alpha_0|X|$
is at most
\begin{equation}\label{eq:flag-tail}
 4096^{K_0}J(1+ed)
       \left(\frac{2\cdot 2^{-d/2}}{c_0}\right)^{K_0}
   \le 2^{-C_0B_0}
\end{equation}
for sufficiently large $B_0$, by the choice of $K_0$. Outside this
event, removing a largest separable subset leaves at most a fraction
$1-\alpha_0$ each time. Thus $1+\ln(|Y|)/\alpha_0=O(d)$ steps suffice,
even with repeated images.
\end{proof}

\subsection{One matrix for every center and prefix}\label{sec:matrix}

\begin{proposition}[Linear table]\label{prop:linear-table}
For a design using \eqref{eq:linear-pass} and all sufficiently large
admissible $B_0$, there is a binary linear injection that works at
every center and prefix for every pass. A small pass has a bounded
number of singleton groups. For a joint pass the distinct projected
points have a partition into $O(d)$ groups with simultaneous jet
independence at all multiples of \eqref{eq:linear-degrees}.
\end{proposition}
\begin{proof}
We sample the inverse map by rows so that the window retains fresh
randomness after the prefix is known. Let $M$ be a square
$B_0\times B_0$ matrix of independent uniform bits acting on a binary
output block. Its rows read the unused bits, prescribed to be zero,
then the level labels in fixed binary bases. We impose invertibility
only at the end.

Fix a pass, a center and a prefix. Let $Y$ consist of the words in
the ball of radius $\lfloor aB_0\rfloor$ that satisfy the first
$(1-x)B_0$ row constraints. First average over these prefix rows,
including those for unused bits. For any positive integer $h_*$,
the expected number of ordered linearly independent $h_*$-tuples
in $Y$ is at most
\[
 2^{h_* h(a)B_0}2^{-h_*(1-x)B_0}
       =2^{h_*(x-C(a))B_0}.
\]
Indeed the binary ball has size at most $2^{h(a)B_0}$ by the
binomial bound, and a random row takes independent uniform values
on independent inputs, also for a nonzero prescribed prefix.
If $|Y|\ge L\ge2^{h_*+1}$ then successive choices outside the
previous span give at least $(L/2)^{h_*}$ such tuples.

For a small pass take $L=2^{h_*+1}$ and for a joint pass take
$L=2^{ed}$, where $ed=\lambda w_*B_0$. In the latter case $L$
eventually exceeds $2^{h_*+1}$. The exponent of the ratio of the
moment bound to $(L/2)^{h_*}$ is at most
$-h_*(C(a)-x+\lambda w_*)B_0+h_*$ in base two, taking
$\lambda w_*=0$ for a small pass. Choosing $h_*$ with
$h_*(C(a)-x+\lambda w_*)>5$ gives
$\Pr(|Y|\ge L)\le2^{-5B_0}$ for large $B_0$.

Now condition on any realization of the prefix rows with $|Y|<L$.
The set $Y$ is fixed and the window rows remain independent uniform
rows. For a joint pass Lemma~\ref{lem:linear-image} with $C_0=5$
bounds the conditional failure probability by $2^{-5B_0}$. Keeping
one representative per distinct label restricts the separable groups.
For a small pass use singletons. Adding the two failure bounds and
summing over at most $2^{2B_0}$ center and prefix pairs per pass
and finitely many passes gives probability tending to zero.
Meanwhile the probability of
invertibility is $\prod_{i=1}^{B_0}(1-2^{-i})$, bounded away from
zero because $\sum_i2^{-i}<\infty$.

For a successful invertible matrix the block encoder is
\begin{equation}\label{eq:inverse}
 (\text{level labels})\longmapsto
 M^{-1}(0,\ldots,0,\text{label bits})^{\mathsf T}.
\end{equation}
It is binary linear and injective. Its completions in the ball
correspond exactly to $Y$ by invertibility. Separable groups can be
tested by finite linear algebra, prescribing value one at the selected
point. Exhaustive search over matrices and partitions is therefore
effective, and testing the separators once certifies all integer
rescalings needed below.
\end{proof}

\begin{remark}[A small list that resists partition]\label{rem:linear-list}
Even an arbitrary binary linear list of the right size can fail our
test. Set $b=32$, $e=1$, $v/P=256$ and take the coordinate subspace
with $d'=d/64$ free scalar coordinates, for $64\mid d$. Its size
$q^{d'}=2^{d/2}$ is below $2^{ed}$. Here $A=16$ and $t=65m$.
Hasse columns in the $d'$ free directions alone must be independent
in each group. They vanish on rows for monomials involving any
other variable. Consequently each group has size at most
\[
 \frac{\binom{t+d'}{d'}}{\binom{m-1+d'}{d'}}
   =\prod_{i=1}^{d'}\frac{t+i}{m-1+i}
   \le\left(\frac{t+1}{m}\right)^{d'}\le66^{d'}.
\]
The same estimate holds at every positive integer rescaling.
At least $(q/66)^{d'}$ groups would be necessary. The construction
selects one map for a specified family of projected balls.
\end{remark}

\section{General injections and the entropy bound}\label{sec:general-table}

We now use the extra symmetry of a uniform injection to obtain the
larger list exponent in \eqref{eq:lambda}. For this section only,
all joint passes follow the general rule.
For a joint pass, a normalized exponent $\lambda$ corresponds to
$q^{\lambda d}=2^{\lambda w_*B_0}$ labels. We will bound the
unprojected mean count on this scale and allow a slightly larger
exponent in the sampling argument. Put $\theta=v/P-1>1.01$ and choose
\begin{equation}\label{eq:degrees}
 m=256d,\quad u_1=(511/2)\theta d,\quad
 t=m+u_1,\quad T=m+(1023/4)\theta d.
\end{equation}
Make the degrees integral by the choice of $B_0$. Then $T-t=\theta d/4$ and
$mv-TP=P\theta d/4$.
For a small-list pass take $m=t=d$ and choose rational $T/d$ strictly between
$1$ and $v/R$, again with integral degrees.

\begin{proposition}[General table]\label{prop:table}
For all sufficiently large admissible $B_0$, one table works at every
center and prefix for all the chosen passes. For a joint pass, its
distinct projected points can be partitioned into $O(d)$ groups such
that in each group the spaces $U_z(t,m)$ form a direct sum. For a
small-list pass a constant number of singleton groups suffices.
\end{proposition}

\subsection{Entropy of a down-set}\label{sec:downset}

Retain the down-set $\mathcal D$ and the rank notation of
Section~\ref{sec:table}. We need more information than the box bound
\eqref{eq:box} gives when $v/P$ is close to two.
Write $a_0=255\theta$, $r_0=a_0/(1+a_0)$, and let $h_g$ be the
entropy in bits of the law proportional to $r_0^i$ on $0\le i<q$.

\begin{lemma}\label{lem:rank}
Uniformly over nonempty $Z\subseteq\F_q^d$, the value rank satisfies
\begin{equation}\label{eq:rank}
 \log_2 H_{u_1}(Z)\ \ge\ (h_g/b)\log_2 |Z|-O_{q,\theta}(1).
\end{equation}
\end{lemma}

\begin{proof}
We lower the typical total degree of a random exponent while keeping
enough entropy to count its possible values. Let $X$ be uniform on
$\mathcal D$. Given the preceding coordinates, the fibers for successive
values of $X_i$ are nested, so its conditional law is decreasing.
A fresh common quantile will couple $X_i$ to $Y_i\le X_i$, with
both laws determined by the past of $X$.

Let $H_L$ be the entropy in bits of the geometric law truncated to
$0,\ldots,L-1$. Then $H_L\ge(h_g/b)\log_2 L$. Indeed, with $z=-\ln r_0$
its entropy in natural units is
\[
 H_L\ln2=\ln\frac{1-e^{-zL}}{1-e^{-z}}+\frac{z}{e^z-1}-\frac{zL}{e^{zL}-1}.
\]
The derivative of the right side with respect to $\ln L$ is
$(zL/(2\sinh(zL/2)))^2$, a decreasing function. The chord from $L=1$
to $L=q$ in this logarithmic coordinate gives the assertion.

\smallskip
\noindent\emph{Entropy under stochastic domination.}
For any decreasing probability law $\rho$ on the $q$ symbols there
exists a law $w$ stochastically below both $\rho$ and the length-$q$
geometric law, with
\begin{equation}\label{eq:entropy}
 \entropy(w)\ge (h_g/b)\entropy(\rho),
\end{equation}
where $\entropy$ denotes entropy in bits.
Write $P_j,G_j$ for the cumulative sums of $\rho$ and the geometric
law on the first $j$ symbols. Take the least concave majorant of the
points $(j,\max(P_j,G_j))$, including $(0,0)$ and $(q,1)$, and let
$w$ be its successive slopes. All vertices have height at most one,
so the final slope is nonnegative and hence so are all slopes.
The height at $j$ is the cumulative mass of $w$, proving both
stochastic bounds.

Cut this polygon at every integer abscissa where it meets $P$. The total
masses of $w$ and $\rho$ on each resulting interval are equal. Inside such an
interval, at every strict slope drop the polygon must meet $G$, because there
is no interior contact with $P$ and all its vertices are data points. At that
drop the preceding slope is at most the corresponding geometric mass and the
next slope is at least the next geometric mass, by majorization of $G$. Thus
consecutive slopes within an interval satisfy $w_{i+1}\ge r_0 w_i$, including
the case of equal slopes.

Ignore intervals of zero mass. On an interval of positive mass and
length $L$, the ratios of the normalized slopes to the length-$L$
geometric probabilities are nondecreasing and have weighted mean
one under those probabilities. Thus the partial sums of the
conditional slopes are bounded above by those of the geometric law. Both
vectors are decreasing, so the geometric law majorizes the conditional law.
Concavity of entropy gives a conditional entropy of at least $H_L$, whereas
the conditional input entropy is at most $\log_2 L$. Adding the common
entropy of the interval label and using $h_g/b\le1$ proves
\eqref{eq:entropy}.

\smallskip
\noindent\emph{From entropy to degree.}
Apply \eqref{eq:entropy} at each step and use common quantiles to
realize $Y_i\le X_i$. Thus $Y\in\mathcal D$. With $X_{<i}$ and
$Y_{<i}$ denoting the respective pasts, the chain rule gives
\[
 \begin{aligned}
 \entropy(Y)&\ge \sum_i\entropy(Y_i\mid X_{<i},Y_{<i})\\
 &\ge (h_g/b)\sum_i\entropy(X_i\mid X_{<i})=(h_g/b)\entropy(X).
 \end{aligned}
\]
The fresh quantile is independent of both pasts. Given
$\mathcal F_{i-1}=\sigma(X_{<i},Y_{<i})$, comparison with the
untruncated geometric law gives
$\mu_i=\mathbb E[Y_i\mid\mathcal F_{i-1}]\le a_0$.
The differences $Y_i-\mu_i$ are pairwise orthogonal by conditioning
on the later past. Their sum has variance at most $dq^2$, and
$u_1-da_0=\theta d/2$. Hence
\[
 \Pr\left(\sum_iY_i>u_1\right)\le
      \frac{dq^2}{(u_1-da_0)^2}=O_{q,\theta}(1/d).
\]
On the complementary event $Y$ has at most $H_{u_1}(Z)$ possible
values. The entropy of the event and the exceptional contribution
together cost at most $1+bd\cdot4q^2/(\theta^2d)$ bits. Since
$\entropy(X)=\log_2|Z|$, this gives \eqref{eq:rank}.
\end{proof}

There is also a classical route to the value rank. Put
$a=\lfloor\log_q|Z|\rfloor$ and let $K_j(i)$ count monomials in $i$
variables of degree at most $j$ with each exponent below $q$.
Then $H_j(Z)\ge K_j(a)$. Indeed, $H_j(Z)$ is the dimension of the
degree-$j$ Reed--Muller code punctured to $Z$. If it were smaller,
the kernel would contain a subcode of dimension
$r=K_j(d)-K_j(a)+1$ supported on at most $q^d-q^a$ positions.
In descending lexicographic order the last $K_j(a)$ exponent
vectors start with $d-a$ zeros. The $r$th therefore represents a
base-$q$ integer at most $q^a-1$. The generalized weight formula
\cite[Theorem~5.10]{HP98}, in the form of
\cite[Theorem~5.4, (8)]{BD18}, gives support at least $q^d-q^a+1$,
a contradiction. For $j\ge d(q-1)$ full grid interpolation suffices.

For $j=u_1$, take $a$ independent digits with the truncated geometric
law above. Their expected sum is at most $aa_0\le da_0$, so the same
tail and entropy estimate gives
$\log_2 K_{u_1}(a)\ge a h_g-O_{q,\theta}(1)$, also clear for $a=0$.
This proves \eqref{eq:rank} since $a>\log_q|Z|-1$. Reduction of
exponents here applies only to values. Formal jets retain the
unreduced monomials.

\begin{lemma}\label{lem:slack}
With the choices in \eqref{eq:degrees} there are at most $2^{g_0 d}$
jet columns per point, where
\[
 g_0=\frac{257\ln257-256\ln256}{\ln2},\qquad h_g>g_0+b\lambda .
\]
\end{lemma}
\begin{proof}
The binomial entropy bound gives
$\binom{m+d-1}{d}\le\binom{257d}{d}\le 2^{g_0d}$.
The entropy in natural units of a geometric law of mean $a_0$ is at least
$1+\ln a_0$ by $(a_0+1)\ln(1+1/a_0)\ge1$. For $z=-\ln r_0$, truncation loses
\[
 -\ln(1-e^{-zq})+zq/(e^{zq}-1)<1/1000,
\]
since $qz\ge q/(1+a_0)\ge\sqrt q/256\ge32$ and the loss is at most
$2(1+zq)e^{-zq}$. Also $g_0\ln2\le1+\ln257$. Thus
$\ln(1.01\cdot255/257)>1/1000$ gives
\[
 (h_g-g_0)\ln 2\ge \ln(255\theta/257)-1/1000
   >\ln(\theta/1.01)\ge b\lambda\ln 2
\]
by \eqref{eq:lambda} and \eqref{eq:capacity}.
\end{proof}

\subsection{Partitioning a uniform sample}\label{sec:sample}

By Lemma~\ref{lem:slack} we can effectively fix a rational $L$ strictly
between $b\lambda$ and $h_g-g_0$.
\begin{lemma}\label{lem:sample}
A uniform sample without replacement from $\F_q^d$ of size at most
$2^{Ld}$ has a partition as in Proposition~\ref{prop:table} with
probability at least $1-2^{-4B_0}$ for all sufficiently large admissible
$B_0$.
\end{lemma}
\begin{proof}
The empty sample needs no groups. If every sufficiently large subset
contains an independent group of at least a fixed fraction of its size,
we can remove such groups repeatedly. If this condition fails, no
ordering of the offending subset can give enough acceptances in the
scan below. We expose the sample in uniform order and bound failures
simultaneously over subsets of positions. Fix
$l=2^{yd}$ positions before seeing their values and scan them in
order. Accept $z$ if $v_{u_1}(z)$ lies outside the span of the
order-$m$ jet columns of earlier accepted points at degree $u_1$.
On acceptance there is a polynomial of degree $\le
u_1$ vanishing to order $m$ at the earlier accepted points and nonzero at
$z$. Its multiples by polynomials of degree $<m$ realize arbitrary jets at
$z$, because its Taylor series is a unit there, and vanish to order $m$ at
the earlier accepted points. These products have degree at most $u_1+m-1\le
t$. Thus the accepted set has the direct-sum property at degree $t$ by
induction. The acceptance rule uses just the new \emph{value} column.

The set of points causing rejection has rank at degree $u_1$ at most
$l\,2^{g_0 d}$. By \eqref{eq:rank} its density is at most $2^{-(L-y+\nu)d}$
for some fixed $\nu>0$, uniformly in $0\le y\le L$ and large $d$. Indeed, for
a nonempty rejection set the negative binary logarithm of the density divided
by $d$ is at least
\[
     \frac b{h_g}(h_g-g_0-L+L-y)-O(1/d)
\]
and $h_g\le b$, so $\nu=(h_g-g_0-L)/2$ suffices. The points in the
fixed positions are uniform without replacement. Since $L<b$, even $2^{Ld}$ revealed
points occupy less than half of the space for large $d$. Hence the
conditional rejection probability is at most twice that density bound.

Choose $\eta>0$ so small that $\eta(L+\nu)<\nu/4$. The probability that some
subset of size $l$ has fewer than $\eta l$ acceptances is at most
\[
 (\mathrm e\,2^{(L-y)d})^l\, 2^l\,
       (2\cdot 2^{-(L-y+\nu)d})^{(1-\eta)l}
 \ \le\ 2^{-\nu dl/2}
\]
for all large $d$. The first factor counts possible subsets from
above and the second allows every pattern of rejection positions.
The binary logarithm per position is at most
$O(1)+d[\eta(L-y+\nu)-\nu]$. Choose a fixed integer $K$ with
$\nu Kd/2>4B_0$ by a fixed linear margin, possible since $d/B_0$
is fixed. The geometric sum over $l\ge K$ is then at most $2^{-4B_0}$.
The simultaneous bound allows adaptive removal of the accepted
portion of each remaining subset. Using singletons below $K$ gives
$O(d)$ groups since the logarithm of the sample size is $O(d)$.
The resulting partition is a property of the set.
\end{proof}

\subsection{One table for all passes}

\begin{proof}[Proof of Proposition~\ref{prop:table}]
Choose a uniform injection of the labels of all levels into the binary
block. For any fixed prefix and center, there are $2^{xB_0}$ possible
completions and the radius-$a$ ball contains at most $2^{h(a)B_0}$
words. Thus the mean count in the ball is at most
$\mu=2^{(x-C(a))B_0}$. Counting subsets of $l$ completions and exposing
their images without replacement bounds the probability of at least
$l$ hits by
\[
 \binom{2^{xB_0}}{l}2^{-lC(a)B_0}\le(\mathrm e\mu/l)^l.
\]
For a small pass the mean is exponentially small, so a constant cap suffices
to bring failure below $2^{-4B_0}$. For a joint pass the mean is at most
$2^{b\lambda d}$ by \eqref{eq:capacity}. With $l=\lfloor2^{Ld}\rfloor+1$,
the gap $L-b\lambda>0$ makes the probability of at least $l$ hits
at most $2^{-4B_0}$ for large $B_0$.

Even conditional on the count bound and the size of the distinct projected
list, that list is a uniform subset. Permute the labels of the window within
the prefix, moving all their completions along with them. This preserves the
injection law and the count event. Lemma~\ref{lem:sample} therefore applies.
A union bound over the fixed set of passes and at most $2^{2B_0}$ pairs of
prefixes and centers proves existence for every sufficiently large admissible
$B_0$. The table and the partitions can be found by finite exhaustive search,
testing sizes and ranks. The search cost depends only on the design. Later
pruning of lists requires no randomness.
\end{proof}

\begin{remark}[Why the source of the lists matters]\label{rem:arbitrary}
A cardinality bound alone would not imply the partition property.
Take the full coordinate subspace with $d'$ free entries in $d$
dimensions. Even the value columns at degree $t$ have rank at most
$\binom{t+d'}{d'}$, so at least $q^{d'}/\binom{t+d'}{d'}$ groups
are needed. For $q=2^{26}$, $d'=d/100$ and $t=767d$ this grows
exponentially, since
\[
 \binom{t+d'}{d'}\le(\mathrm e\cdot76701)^{d'}<2^{18d'} .
\]
These are admissible scales in \eqref{eq:degrees} with $\theta=2$,
and the normalized exponent $1/100$ is less than
$\log_2(2/1.01)/26$. Selecting the binary table excludes precisely
the kind of concentration that defeats the rank estimate for a group.
\end{remark}

\section{Interpolation on the surviving set}\label{sec:interp}

Both constructions now supply independent jets within each group
at every scale the pass will use. A single interpolation equation
can leave a positive-dimensional family. We add equations successively,
carrying forward the constraints already imposed. The number of
coefficients available for the next equation will depend on a Hilbert
function at degree $T$,
while the number of local constraints will depend on its value at
degree $t$. We first compare these dimensions.

Let $F$ be a function field over $\F_q$ with $N$ distinct rational
block places $P_i$, another rational place $P_\infty$ and genus
$g\le c_gN$. Write $\mathcal L(D_*)=\mathcal L(D_*P_\infty)$ for
the space of functions regular off $P_\infty$ with pole order at
most $D_*$ there, including zero. For passes over the suffix, $q$
in this section denotes their own field size.
A tuple $f$ in the window has entries regular off infinity with pole
orders at most $PN$ (take $P=R$ in a small pass). It is a \emph{target}
if $f(P_i)$ belongs to the projected list at $P_i$ for at least $vN$
indices $i$.

For one pass let $G\ge1$ bound the actual group counts over the
chosen partitions at every center and prefix. Fix $c_g\ge g/N$.
For the \emph{current level} we have $0<r<s$ and
$h_0=r+1\le s\le d$. Since the parity
fraction is fixed and positive and the window has fixed width,
$h_0\ge c_2d$ for some $c_2>0$. We will cut the components of
dimension at least $h_0$ and record equations for the smaller ones.

Work over an algebraically closed field. For a reduced affine set
$X$ in $d$-space let $\mathcal B_j$ be the space of polynomial
functions on $X$ of degree at most $j$ and set
$H_j=H_j(X)=\dim\mathcal B_j$. This is the dimension of the span
of its value columns, as the annihilator consists of polynomials
vanishing on $X$.

For a given pass we choose a terminal degree $\tau$ independent of
$X$, and a positive rational $\zeta$. For each nonempty $X$ whose
components have dimension at least $h_0$, we need integers $m,t,T$
with $m-1\le t<T\le \tau$ for which each group has independent jets
at degree $t$ and order $m$, and
\begin{equation}\label{eq:need}
 TP\le m(v-\zeta),\qquad m\zeta\ge4c_g,\qquad
 H_T>L_0 H_t,\qquad L_0=\frac{4G}{\zeta}.
\end{equation}
The first two inequalities leave enough room in the pole bound for
the coefficients of a new equation. The last one compares the number of coefficients with
the number of constraints. We give the choices separately because
the product in Lemma~\ref{lem:linear-image} makes $t/d$ unbounded
as $B_0$ grows.

\subsection{Choosing a multiplicity for a linear table}\label{sec:scales}

For a linear joint pass start at $m_0,t_0$ from
\eqref{eq:linear-degrees}. Put
\[
 \begin{gathered}
 m_i=2^i m_0,\qquad t_i=(4A+1)m_i,\qquad T_i=2t_i=t_{i+1},\\
 \zeta=v-2(4A+1)P,\qquad \kappa=2 .
 \end{gathered}
\]
Here $\zeta>0$ since $2(4A+1)=64\cdot2^e+2<128\cdot2^e$.
Proposition~\ref{prop:linear-table} supplies jet independence at
all these scales with the same partition.

For a small pass with a linear table set
$\rho=(v/P-1)/4>0$, take $t_0=d$ with $1/d\le\rho$, and put
\[
 \begin{gathered}
 m_i=t_i,\qquad T_i=\lceil(1+\rho)t_i\rceil=t_{i+1},\\
 \zeta=v-(1+2\rho)P>0,\qquad \kappa=1+\rho .
 \end{gathered}
\]
The groups are singletons and $T_i\le(1+2\rho)t_i$.
In both cases $T_iP\le m_i(v-\zeta)$ and
$t_i\ge \kappa^i t_0$. As $G=O(d)$ and $h_0\ge c_2d$, for all
sufficiently large admissible $B_0$ we have
\begin{equation}\label{eq:start}
 \kappa^{h_0}>L_0,\qquad m_0\zeta\ge4c_g .
\end{equation}
Fix such a block length. Choose a positive integer $I_*$ with
\begin{equation}\label{eq:telescope}
 \binom{t_{I_*}+h_0}{h_0}>
       L_0^{I_*}\binom{t_0+d}{d},\qquad \tau=t_{I_*}.
\end{equation}
The left side is at least $\kappa^{I_* h_0}t_0^{h_0}/h_0!$, so the
search terminates by \eqref{eq:start}.

On an irreducible component of dimension at least $h_0$, some
$h_0$ coordinates are algebraically independent. Their monomials
give the left side of \eqref{eq:telescope} as a lower bound for
$H_{\tau}$, while $H_{t_0}\le\binom{t_0+d}{d}$. Telescoping the
ratios $H_{t_{i+1}}/H_{t_i}$ gives some $i<I_*$ with
$H_{T_i}>L_0H_{t_i}$. This proves \eqref{eq:need}. The index may
change after each cut. The terminal degree $\tau$ stays fixed.

\subsection{Growth at nearby degrees for a general table}\label{sec:growth}

For the general table the initial degrees are proportional to $d$.
We can keep $m,t,T$ fixed throughout a pass, even when $T/t$ is
close to one. Products of spaces below denote spans of products,
so $\mathcal B_i\mathcal B_j=\mathcal B_{i+j}$.

\begin{lemma}\label{lem:growth}
Suppose $X$ is nonempty and every irreducible component has dimension at
least $h_0$. For $T=t+s_0$ and any positive integer $k_0$,
\begin{equation}\label{eq:growth}
 \left(\frac{H_T}{H_t}\right)^{k_0}
 \ \ge\ \frac{\binom{k_0s_0+h_0}{h_0}}{\binom{t+d}{d}} .
\end{equation}
\end{lemma}
\begin{proof}
Petridis's minimal growth argument \cite{Petridis} has a linear
counterpart in commutative algebras \cite[Theorem~4.2]{Lec11}.
The latter uses a finite set of units as multipliers. Here the
reduced coordinate ring embeds in the product of the fraction fields
of its components. For any member of $\mathcal B_{s_0}$, adding a
scalar avoids zero in every factor except for finitely many choices
of that scalar. Since the ground field is infinite and $1\in
\mathcal B_{s_0}$, a shifted basis together with $1$ gives a spanning
set of units in this product. We give the dimension argument directly
in the coordinate ring to allow arbitrary multipliers.

Choose a nonzero subspace $W\subseteq\mathcal B_t$ minimizing
$\alpha=\dim(\mathcal B_{s_0}W)/\dim W$. For any finite-dimensional space of
multipliers $C_0$,
\[
 \dim(\mathcal B_{s_0}C_0 W)\le\alpha\dim(C_0 W).
\]
Add the multipliers of a basis one at a time. If $V_0$ is the span
of the products already obtained with $W$, set
$W'=\{w\in W:cw\in V_0\}$ for the next multiplier $c$. The increase
of $\dim(C_0W)$ is $\dim W-\dim W'$. The increase on the left is
the rank of multiplication by $c$ from $\mathcal B_{s_0}W$ into the
quotient by $\mathcal B_{s_0}V_0$. Its kernel contains
$\mathcal B_{s_0}W'$ even if $c$ is a zero divisor. Thus this rank
is at most the left side below, and minimality gives
\[
 \dim(\mathcal B_{s_0}W)-\dim(\mathcal B_{s_0}W')
 \le\alpha(\dim W-\dim W'),
\]
also when $W'=0$. This proves the assertion without dividing by the
multiplier $c$. Iterating with $C_0=\mathcal B_{is_0}$ gives
$\dim(\mathcal B_{k_0s_0}W)\le\alpha^{k_0}\dim W$.

A nonzero member of $W$ is nonzero on some irreducible component.
Choose $h_0$ algebraically independent coordinate functions there.
Their monomials of degree at most $k_0s_0$ times that member are
independent, since the component has an integral coordinate ring.
Thus
\[
 \binom{k_0s_0+h_0}{h_0}\le\alpha^{k_0}\dim W
  \le (H_T/H_t)^{k_0}\binom{t+d}{d},
\]
where the last step uses $W\subseteq\mathcal B_t$ and tests the
minimization on all of $\mathcal B_t$.
\end{proof}

For the parameters of Proposition~\ref{prop:table} both $s_0=T-t$
and $t$ are positive fixed multiples of $d$. Choose $k_0$ sufficiently large but
fixed. Indeed, the numerator in \eqref{eq:growth} is
\[
 \prod_{i=1}^{h_0}(1+k_0s_0/i)
       \ge(1+k_0s_0/d)^{c_2d},
\]
whereas the denominator is at most $2^{t+d}$. Choose $k_0$ so that
$c_2\log_2(1+k_0s_0/d)>1+t/d$. We obtain
\begin{equation}\label{eq:ratio}
 H_T/H_t \ge 2^{c_3d}
\end{equation}
with $c_3=(c_2\log_2(1+k_0s_0/d)-1-t/d)/k_0>0$, independently
of $X$. A small parity fraction may greatly increase the required
block length.

Take $\tau=T$ and $\zeta=v-TP/m>0$. Since $m$ grows linearly in
$d$ and $G=O(d)$, \eqref{eq:ratio} gives \eqref{eq:need} for all
large admissible $B_0$. In the proof of \eqref{eq:growth} the
multipliers need not be units. This is useful for a reducible $X$,
where the coordinate ring can have zero divisors.

\subsection{Separating components by localization}\label{sec:split}

\begin{definition}[Property (E)]\label{def:systems}
A system for the current level supplies a nonzero polynomial over $F$
in the variables of each $h_0$-subset of its $s$ entries. It covers
a tuple if all these polynomials vanish on the indicated entries.
A collection has property \textup{(E)} if it covers the current
entries of every target, with the number of systems and the polynomial
degrees bounded in terms of the fixed design.
\end{definition}

For each target, one saved system must hold on its current entries
at every information place. Different targets may use different
systems. To obtain this simultaneous coverage, we maintain an ideal
$I$ in the $d$ variables over $F$, initially zero. Let $X$ be the
reduced union of the components of its zero set over $\overline F$
of dimension at least $h_0$. We seek a linear space for the next
cut and, for solutions outside that space, one relation on each
$h_0$-subset of coordinates.

The field $F$ need not be perfect. Powering the monomial columns
lets us compute a space over $F$ that describes the reduced components
over $\overline F$. Working at the terminal degree makes every
candidate projection available.

\begin{lemma}\label{lem:split}
For the chosen terminal degree $\tau$ one can compute a $q$-power
$Q$ and a subspace $V_*\subseteq F^{\binom{\tau+d}{d}}$ whose
extension to $\overline F$ is
\[
 V_{*,\overline F}=\Span\{v_\tau(y)^{[Q]}:y\in X\},
\]
where brackets denote entrywise powering. Its projection to every
degree $j\le\tau$ has dimension $H_j(X)$. One can also
compute a nonzero $G_J\in F[Y_J]$ for every $h_0$-subset $J$ of the
$d$ variables such that each solution $y$ of $I$ satisfies
\begin{equation}\label{eq:split}
       v_\tau(y)^{[Q]}\in V_{*,\overline F}
       \quad\text{or}\quad
       G_J(y_J)=0\ \text{for every }J.
\end{equation}
The degrees, Frobenius power $Q$, and numbers of operations over $F$ have
computable bounds in terms of the field size $q$, the dimension, the degree
parameters, and the number of input equations.
\end{lemma}

\begin{proof}
First identify the components that localization retains. Set
$A=\overline F[Y]$, $\bar I=IA$ and
$S_J=\overline F[Y_J]\setminus\{0\}$. The contraction to $A$ of
$\sqrt{S_J^{-1}\bar I}$ is the intersection of the minimal primes
of $\bar I$ disjoint from $S_J$, with empty intersection $A$.
Indeed localization commutes with radicals and finite intersections,
and exactly these primes survive and contract to themselves.
Disjointness means that the coordinates in $J$ are algebraically
independent on the component. A transcendence basis can be chosen
among its coordinates, so a component survives for some $J$ exactly
when its dimension is at least $h_0$. Intersecting the contractions
over $J$ gives the vanishing ideal of $X$ by the Nullstellensatz
in $A$.

Choose a common $q$-power $Q$ as justified below. For every polynomial
$P_0$ of degree at most $\tau$, vanishing on $X$ is then equivalent
to membership of $P_0^Q$ in every $S_J^{-1}\bar I$. To compute the
rows $a$ for which $\sum_{|\nu|\le\tau}a_\nu Y^{Q\nu}$ passes these
membership tests, work first over $F(Y_J)$ in the remaining variables.
Take Gr\"obner normal forms of the individual monomials, clear
denominators and compare coefficients in $Y_J$. The resulting
linear equations over $F$ give the same tests after scalar extension,
since the bases remain Gr\"obner bases over $\overline F(Y_J)$.

Over $\overline F$, write $a_\nu=b_\nu^Q$. The test polynomial is
$(\sum_\nu b_\nu Y^\nu)^Q$, so the computed rows after extension
are exactly the annihilator of the powered columns on $X$. Their
orthogonal complement over $F$ gives $V_*$ without extracting roots
in $F$. Frobenius is a semilinear bijection over $\overline F$,
preserving the ranks of all degree projections. For $X=\varnothing$
the space $V_*$ is zero.

For each $J$ and each row $a$ of a basis of this row space, clear
denominators in its membership identity to obtain
\[
 0\ne D_{a,J}\in F[Y_J],\qquad
 D_{a,J}\sum_{|\nu|\le \tau} a_\nu Y^{Q\nu}\in I.
\]
Take $G_J=\prod_a D_{a,J}$, interpreting an empty product as $1$.
If a powered column fails the first alternative of \eqref{eq:split},
some basis row pairs nontrivially with it. For this row the displayed
identity forces $D_{a,J}(y_J)=0$ for every $J$, as required.

\smallskip
\noindent\emph{Uniform bounds.}
The zero polynomial passes automatically. For a nonzero $P_0$ in
the localized radical, adjoining $1-ZP_0$ produces the unit ideal.
In a representation of $1$ substitute $Z=1/P_0$ and clear denominators
using the largest $Z$-degree of the remaining multipliers. This puts
the corresponding power of $P_0$ in the localized ideal. A bound
independent of its coefficients therefore lets us fix one $q$-power
$Q$ at least that large before solving for the rows. The initial
degree bound must include $\tau+1$ for the added generator.

In graded Buchberger reduction with initial degree bound $D_0\ge1$, the $i$th
appended reduced nonzero remainder has degree at most $2^iD_0$ by the pair
construction. Its leading exponent cannot dominate any earlier appended
exponent coordinatewise, since the remainder is reduced. The tree of such
sequences is finitely branching and has no infinite branch by Dickson's
lemma. Exhausting it bounds the number of additions. Process each pair once.
Graded division takes a bounded number of steps since only boundedly many
monomials occur. Track generator representations through the same operations
to bound their degrees as well. This gives the required uniform power and
then bounds the membership computations with that power. Degrees in rational
parameters can at most double per elementary operation on fractions of a
common degree bound. We use only a bounded number of rounds below, so
compositions of these bounds remain independent of $N$.
\end{proof}

At every application of Lemma~\ref{lem:split}, save the second
system of \eqref{eq:split} restricted to subsets of the current
entries. This retains every target that leaves the first alternative.
We next cut down the linear span in that alternative.

\subsection{Local modules and the next equation}\label{sec:local}

\begin{proposition}\label{prop:systems}
For sufficiently large admissible block sizes, the projected lists
of either Proposition~\ref{prop:linear-table} or
Proposition~\ref{prop:table} admit an effective collection with
property \textup{(E)}.
\end{proposition}
\begin{proof}
If $V_*=0$, the saved system covers all remaining solutions, since
the powered column contains $1$. Otherwise, compute the ranks of
the projections of $V_*$ and choose $m,t,T$ as in \eqref{eq:need}.
Let $V$ denote the degree-$T$ projection of $V_*$. Write
$w=H_T(X)$ and $w'=H_t(X)$, using $w$ locally for a dimension.
Choose $w$ pivot coordinates projecting $V$ isomorphically onto
$F^w$. To ensure that the new equation cuts the span, seek a
nonzero row $A$ supported on these positions with free coefficients
\[
 A_j\in\mathcal L(\lfloor Q\sigma N\rfloor),\qquad
 \sigma=m\zeta/2 .
\]
Its restriction to $V$ is nonzero by surjectivity onto the pivot
coordinates. We want one with
$A v_T(f)^{[Q]}=0$ identically for every remaining target satisfying
the first alternative of \eqref{eq:split}.

\smallskip
\noindent\emph{Integral lattices.}
At $P_i$ choose a local parameter $\pi$ and use $\mathcal
R=\F_q[\pi]/(\pi^{mQ})$. Write $\mathcal O_i$ for the local ring. Let $V_i$
be the reduction in $\mathcal R$ of the integral lattice $V\cap\mathcal
O_i^{\binom{T+d}{d}}$. It is free of rank $w$. In a basis matrix
of $V$, choose a nonzero maximal minor of minimum valuation. After
normalizing that minor to the identity, all entries are integral
by Cramer's rule. The pivot entries of any integral vector give
its coefficients in this basis. The lattice is therefore a direct
summand and the basis stays free on reduction. The projection of
$V_i$ to degree $t$ is contained in the reduction of the integral
lattice of the projected field space, so has $\F_q$-dimension at
most $mQw'$. Only this inclusion is needed.

At each listed $z$ require that the row $A$ reduced in $\mathcal R$ kill the
entire module
\begin{equation}\label{eq:module}
          M_{i,z}= V_i\cap (U_z(T,m)\otimes_{\F_q}\mathcal R).
\end{equation}
These conditions are linear over $\F_q$. The number of independent
scalar conditions is at most $\dim_{\F_q}M_{i,z}$, with no further
factor of $mQ$. For each vector in an $\F_q$-basis impose only that
the coefficient of $\pi^{mQ-1}$ in its pairing with $A$ vanish. This
forces the same condition on every vector $u$ in the module, hence on
$\pi^{mQ-1-j}u$ for $0\le j<mQ$. But
\[
 [\pi^j](Au)=[\pi^{mQ-1}]\bigl(A(\pi^{mQ-1-j}u)\bigr),
\]
which gives all lower coefficients as well.

\smallskip
\noindent\emph{Counting conditions.}
Projection to degree $t$ is injective on each jet module. Within
one group the projected columns have a left inverse over $\F_q$,
which remains a left inverse over $\mathcal R$. Their modules
are thus in direct sum. Consequently within a group
\[
 \sum_z\dim_{\F_q}M_{i,z}\le mQ w'.
\]
The total cost is at most $NGmQw'$. Riemann--Roch and
$\lfloor Q\sigma N\rfloor+1\ge Q\sigma N$ give at least
$w(Q\sigma N-g)$ unknown scalars. By \eqref{eq:need} and $Q\ge1$,
\[
 w(Q\sigma N-g)\ge wQm\zeta N/4>NGmQw'.
\]
Thus scalar linear algebra finds a nonzero row. The containment of
the projected lattice and the injectivity on each jet are both used
here. Charging every point separately would lose the common bound
$mQw'$.

\smallskip
\noindent\emph{Vanishing and termination.}
For a hit $f(P_i)=z$, all terms of total order at least $m$ in $f-z$ vanish
modulo $\pi^{mQ}$ after taking the $Q$-th power. The jet columns have
coefficients in $\F_q$ fixed by that power. For a target in the first
branch, $v_T(f)^{[Q]}$ belongs to $V$ because it is defined over $F$
and satisfies the defining linear equations after scalar extension.
It is integral at $P_i$. Thus the column reduces
into \eqref{eq:module}. Its pairing with $A$ has at least $mQvN$ zeros with
multiplicities, and pole degree at most $Q(\sigma+TP)N<mQvN$. It vanishes
identically.

Adjoin the equation $A v_T(Y)^{[Q]}=0$ to $I$. Every new component
of dimension at least $h_0$ lies in an old one of dimension at least
$h_0$. Regard $A$ as a row at degree $\tau$ by padding it with
zeros. It acts nontrivially on $V_*$ because $V$ is its degree-$T$
projection. Hence the old $Q$-powered columns of degree $\tau$ on
the new high-dimensional union span a proper subspace of
$V_{*,\overline F}$. Their dimension is the ordinary Hilbert
function at $\tau$ of that union. Thus $H_\tau$ decreases strictly
even when both $Q$ and the interpolation scale change at the next
step. With $D_\tau=\binom{\tau+d}{d}$ there are at most $D_\tau$
strict drops. Applying \eqref{eq:split} before each cut and once at
termination gives at most $D_\tau+1$ saved systems. Each target
either satisfies a saved system when it leaves the first branch
or survives to the terminal save. This proves property \textup{(E)}.
In particular, a point carried by the first branch need not itself lie on a
high-dimensional component. Its membership in the linear span is enough.
\end{proof}

\section{Recovering encoded solutions}\label{sec:recover}

Property (E) gives equations on every $r+1$ entries of a level.
At auxiliary places, called \emph{information places}, we impose $r$
parity equations that force each such system to have only a bounded
number of solutions. We then group a fixed number of places using a
short linear code. This keeps the residue field size at $O_p(N^8)$
even for very large folding widths. Here and below the subscript $p$
includes the slacks chosen as functions of $p$.

\subsection{A parity graph at the information places}\label{sec:graph}

The graph must work before the received word is known. The uniform
bounds in Lemma~\ref{lem:split} over the bounded number of cuts give
one degree bound $\Delta$ for every system in (E) that can arise.
For a level of $s$ entries and $r$ parity entries, take an $r\times s$
Vandermonde matrix $A_*$ with rows of powers $0,\ldots,r-1$ at
distinct elements of a finite extension $E$ of the scalar field,
$|E|\ge s$. Any $r$ columns are independent. Choose a positive
integer $a$ with $2^a>\Delta+1$ and set $e_i=2^{ai}$ for
$1\le i\le s$. Use the graph
\begin{equation}\label{eq:graph}
 A_* (z_i^{e_i})_{i=1}^s=0 .
\end{equation}
The first $s-r$ entries are free. Solve the nonsingular system on the last
$r$ powered entries, then invert the Frobenius powers, which permute $E$.
More precisely, raising to a power of two is an $\F_2$-linear
automorphism of $E$, so its inverse is also $\F_2$-linear. The
intermediate solve is $E$-linear. Completion of the graph is
therefore a binary linear map of the free symbols, even though the
different Frobenius powers need not give an $E$-linear map.

\begin{lemma}\label{lem:graph}
After specialization at an information place, a saved system together
with \eqref{eq:graph} has boundedly many solutions over the algebraic
closure. Its $E$-points can be found in $O_p(|E|+1)$ field operations.
\end{lemma}
\begin{proof}
At the given place divide each equation of (E) by one of its nonzero
coefficients of minimum valuation. All coefficients become integral
and one becomes a unit. Reduction therefore gives a nonzero polynomial
of degree at most $\Delta$ satisfied by every specialized regular
solution. A nonzero constant gives an empty list.

In their construction of variety-evasive sets, Dvir, Koll\'ar and
Lovett \cite[Theorem~2.1]{DKL} use nonvanishing minors and pairwise
coprime exponents. Here the relations on every $r+1$ coordinates
let us use separated Frobenius powers. If the affine intersection over
$\overline E$ had positive dimension, it would contain an irreducible
curve. On the smooth projective model of that curve a nonconstant
coordinate has a pole. At such a place write $w_i$ for each positive
pole order. At the maximal value of $e_iw_i$ the leading coefficients
in \eqref{eq:graph} give a dependence among the corresponding columns
of $A_*$. At least $r+1$ indices must tie.

On any $r+1$ tied indices the sorted $w_i$ have successive ratios
at least $2^a$. For two distinct monomials of degree at most $\Delta$,
let $W$ be the largest weight at which their exponents differ.
The larger exponent contributes an advantage of at least $W$ in
pole order. The opposing monomial can recover at most
$\Delta W/2^a<W$ from all smaller weights together. The prescribed
nonzero equation on these coordinates thus has a unique term of
largest pole order and cannot vanish.

Each successive hypersurface multiplies the sum of component degrees
by at most $\max(2,\Delta,e_s)$ by affine B\'ezout, retaining components
already contained in the hypersurface. This gives the uniform bound
\[
 L_*=\max_{\text{levels}}\,\max(2,\Delta,e_s)^{r+\binom{s}{r+1}} .
\]

For the specialized equations over $E$, the unit ideal gives an
empty list. Otherwise the quotient is zero-dimensional, so the
initial ideal contains a pure power of each variable. A Gr\"obner
basis of bounded degree as in Lemma~\ref{lem:split} bounds these
powers and hence the number of standard monomials, even for a
nonreduced quotient. If its dimension is $D'$, the first $D'+1$
powers starting with $1$ of any one coordinate are dependent.
This gives a nonzero univariate equation per coordinate. Scan $E$
separately for each equation, then check only the bounded product of
root lists. The cost after specialization is $O_p(|E|+1)$ field
operations.
\end{proof}

\subsection{A short code over all extensions}\label{sec:short}

A word has \emph{full agreement} if its symbol belongs to the list
at every position. We need a bound on the number of such words
before choosing the folding width. One short code must keep this
bound under every scalar extension of its field.

\begin{lemma}\label{lem:short}
Fix $0<\epsilon<1/4$ and an integer $L\ge\max(2,L_*)$ bounding the
input list sizes. There is a bound $L_1=L_1(L,\epsilon)$ with the
following property. For arbitrarily large $k_1$ one can construct a
linear $[D_1,k_1]$ code of rate at least $1-\epsilon$ over a finite
extension $K$ of the scalar field such that over every extension of $K$ at most $L_1$
words have full agreement with any such lists.
\end{lemma}
\begin{proof}
If $t_1$ independent words had full agreement, they would take
at most $L$ distinct values in every row. We exclude this event
with $t_1>L/\epsilon$ fixed and set $L_1=L^{t_1-1}$. For sufficiently
large $D_1$, the choice $k_1=\lceil(1-\epsilon)D_1\rceil$ gives
$t_1(D_1-k_1)\ge t_1(\epsilon D_1-1)>LD_1$.
Over a field $K$ of size $Q_0$, a random $D_1\times k_1$ matrix
has probability at most $Q_0^{k_1-D_1}$ of noninjectivity by a union
bound. For fixed independent inputs the row outputs are independent
uniform tuples in $K^{t_1}$. At most $Q_0^L L^{t_1}$ tuples use at
most $L$ values. Summing over input tuples bounds the probability
of the event by
\[
        Q_0^{k_1t_1}(Q_0^L L^{t_1}/Q_0^{t_1})^{D_1}.
\]
The exponent $k_1t_1+(L-t_1)D_1$ of $Q_0$ is negative. Thus the sum of the
two bounds is below one for sufficiently large $K=\F_{q^{b_0}}$ with
$Q_0>t_1$. A finite search finds a successful matrix.

If such an independent tuple existed over an extension, impose all the
equalities in its rowwise collision pattern. Further equalities are harmless.
This gives a linear system over $K$. Some $t_1$-minor of the input tuple is
nonzero at the given solution, hence is a nonzero polynomial of degree at
most $t_1$ in the free coordinates. Since $Q_0>t_1$, it is nonzero somewhere
over $K$ by univariate root counting in each variable, a contradiction.
This works even over infinite extensions. The span of the agreeing
words therefore has dimension at most $t_1-1$ and projects injectively
onto a set of that many or fewer pivot positions. The original words
each have at most $L$ choices per pivot, giving the bound $L_1$.
To recover them enumerate at most $L^{D_1}$ choices and test code
membership. The number of choices is
independent of $N$.
\end{proof}

\subsection{Folded recovery with full agreement}\label{sec:fold}

The exponent of the field size must stay independent of the list
bound. We use folded evaluation \cite{GR08} and linear-algebraic
interpolation \cite{Gur11} to obtain an affine space. We can filter
it by branching on whole listed blocks.

For $m_1$ blocks of $k_1$ entries over $E\supseteq K$, use $m_1k_1\le |E|-1$
consecutive powers of a primitive element $\lambda_1$, starting with exponent
zero. Evaluate a polynomial $P_1$ of degree less than
$b_1=\lfloor(1-\epsilon)m_1k_1\rfloor$. Group into blocks, then apply the
short code to each block. The input to folded recovery after undoing the
short code consists of at most $L_1$ tuples per block.

\begin{lemma}\label{lem:fold}
For suitable fixed $a_1,k_1$ and all sufficiently large $m_1$, one
can recover every polynomial with full agreement by linear algebra
and a bounded number of branches. There are at most $L_1^{a_1-1}$
such polynomials.
\end{lemma}
\begin{proof}
With $L_1$ fixed independently of $k_1$ and $E$, choose $a_1$ with
$L_1/(a_1+1)<\epsilon/4$. Choose an attainable $k_1$ in
Lemma~\ref{lem:short} large enough that $W_1=k_1-a_1+1>0$ and
$(a_1-1)/W_1<\epsilon/4$. Write $h_1=\lfloor L_1m_1W_1/(a_1+1)\rfloor$.
Interpolate a nonzero tuple $A_0,\ldots,A_{a_1}$ of polynomials with
respective degree bounds $h_1+b_1-1,h_1,\ldots,h_1$. For every listed tuple
$z$ in block $i$ impose
\[
 A_0(x)+\sum_{j=0}^{a_1-1} A_{j+1}(x)z_{u+j}=0,\quad
 x=\lambda_1^{ik_1+u},\quad 0\le u<W_1 ,
\]
using zero-based entries and blocks. The floor in $(a_1+1)h_1$
loses at most $a_1$, so the number $(a_1+1)h_1+a_1+b_1$ of unknowns
exceeds $L_1m_1W_1$ as soon as $b_1\ge1$. A message with full
agreement makes the polynomial
\[
 A_0(X)+\sum_{j=0}^{a_1-1} A_{j+1}(X)P_1(\lambda_1^j X)
\]
vanish at the $m_1W_1$ distinct window starts. Its degree is at most
$h_1+b_1-1<m_1W_1$, since
\[
 \begin{aligned}
 \frac{h_1+b_1}{m_1W_1}
 &\le\frac{L_1}{a_1+1}
   +(1-\epsilon)\left(1+\frac{a_1-1}{W_1}\right)\\
 &<\frac{\epsilon}{4}+(1-\epsilon)(1+\epsilon/4)<1.
 \end{aligned}
\]
It therefore vanishes identically. If all the shifted coefficients
$A_1,\ldots,A_{a_1}$ are zero, then $A_0\ne0$ and there is no such
message. Otherwise let $u_0$ be the least degree with a nonzero
coefficient in at least one of $A_1,\ldots,A_{a_1}$. At degree
$u_0+i$ the multiplier of the message coefficient of degree $i$ is
\[
 \sum_{j=0}^{a_1-1}\bigl([X^{u_0}]A_{j+1}(X)\bigr)(\lambda_1^i)^j.
\]
This is a nonzero polynomial of degree at most $a_1-1$ evaluated at
distinct $\lambda_1^i$, so at most $a_1-1$ pivots vanish. The other
terms involve $A_0$ and earlier message coefficients. Each missing
pivot adds at most one dimension, giving either an empty set or an
affine space of dimension at most $a_1-1$.

By injectivity of evaluation, a nonzero direction changes at least
one block. Branch on the at most $L_1$ listed \emph{tuples} there.
Fixing the whole tuple by linear equations removes that direction
on every surviving branch. Test each zero-dimensional leaf against
all lists. This visits a bounded number of nodes and returns at most
$L_1^{a_1-1}$ messages without enumerating $|E|^{a_1-1}$ points.
\end{proof}

\subsection{Information places and the number of bits}\label{sec:bits}

For the current level let $K=\F_{q^{b_0}}$ be the fixed field of
Lemma~\ref{lem:short}. Choose $\ell$ as the least positive multiple
of $b_0$ with $q^\ell\ge N^8$, and take $E=\F_{q^\ell}$ containing
$K$ via a fixed embedding. Thus $N^8\le|E|\le q^{b_0}N^8$.
For the pole bound $D_R=\lfloor RN\rfloor$ and a known integer
genus upper bound $g'$ set
\[
 m_1=\left\lfloor\frac{D_R-2g'}{\ell D_1}\right\rfloor .
\]
We need $m_1D_1$ distinct degree-$\ell$ information places disjoint
from the block places and infinity, with residue fields identified
with $E$. Fix $\eta>0$ below every active margin $R-\gamma$.
Section~\ref{sec:tower} supplies these places and $2g'/N\le\gamma+\eta$
for sufficiently large $N$. Thus $D_R-2g'$ grows linearly with $N$,
whereas $\ell=O_p(1+\log N)$. Hence $m_1$ tends to infinity and
$m_1k_1\le |E|-1$ eventually.

Evaluation from $\mathcal L(D_R)$ onto the prescribed residue
spaces is surjective by Riemann--Roch, since subtracting the
information places leaves degree at least $2g$.
Indeed the dimensions before and after subtraction differ by $m_1D_1\ell$,
the dimension of the residue space over $\F_q$. Fix a linear right inverse.
Choose it by elimination over $\F_q$, setting the free variables
of the linear system to zero. All residue identifications, basis
choices and evaluation positions are fixed independently of the
message.

Each free entry carries an independent polynomial of degree less
than $b_1$ over $E$. Evaluate it in folded blocks and apply the
short code to each block. Place the resulting $m_1D_1$ symbols in
order at the information places. Complete \eqref{eq:graph} at
each place, then apply the right inverse separately to the $s$
coordinate sequences. Evaluate these functions at the $N$ rational
block places. This last evaluation is injective since $D_R<N$.
Folded evaluation and the short code are $E$-linear, and the right
inverse and rational evaluation are $\F_q$-linear. With binary bases
the entire map from free coefficients to block labels is linear
over $\F_2$. Its input has exactly
\[
 (s-r)b_1\ell b
\]
bits.
Now $k_1/D_1\ge1-\epsilon$ and
$m_1D_1\ell\ge D_R-2g'-\ell D_1$. Using $s=wB_0/b$ and the
definition of $b_1$, division by $NB_0$ gives a contribution of at least
\begin{equation}\label{eq:levelrate}
 w(1-r/s)(1-\epsilon)^2(R-2g'/N)-O_p(\log N/N)
\end{equation}
on active levels. The analogous formula holds over the suffix field,
replacing $b$ by $\log_2 q'$.

We also need the upper bound from the same count. Since
$b_1\le m_1k_1$ and $m_1k_1\ell\le D_R$,
\begin{equation}\label{eq:levelupper}
 \frac{(s-r)b_1\ell b}{NB_0}
   \le\frac{s b D_R}{NB_0}\le wR .
\end{equation}
The suffix obeys the same bound.

Fix one saved system and apply Lemma~\ref{lem:graph} at every
information place for that same system. An encoded target covered
by it satisfies its equations globally and is regular at these
places. Thus each free coordinate word has full agreement with
the corresponding projected lists. Lemmas~\ref{lem:short}
and~\ref{lem:fold} give at most $L_1^{(a_1-1)(s-r)}$ combinations
per system, a product over free entries independent of the number
of places. We repeat for each saved system. Re-encoding and the
final distance test remove spurious combinations.

The remaining issue is to supply the function fields, the places and
the required evaluation maps at compatible lengths.

\section{\texorpdfstring{F\kern0.04em unction}{Function} fields at compatible lengths}\label{sec:tower}

A level needs rational places for the transmitted blocks and places of
larger degree for the information symbols. The two scalar fields must
also supply the same number of blocks without losing a fixed fraction
of their rates. Garcia and Stichtenoth introduced an optimal
Artin--Schreier tower in \cite{GS95}. We use their second tower
below and derive the bounds needed for our choice of lengths.
For Riemann--Roch, the different and Hurwitz, local expansions
and Hasse--Weil we use \cite[Sections~1.5, 3.4--3.5, 3.7--3.8,
4.2 and~5.2]{Stich}.

\subsection{Splitting, ramification and genus}\label{sec:genus}

Write $b_2=\sqrt q$ and $S(X)=X^{b_2}+X$. We count the rational
function field $\F_q(x_1)$ as height one. At height $a$ the
second Garcia--Stichtenoth recursion \cite{GS96} is
\[
 S(x_{i+1})=\Phi(x_i),\qquad
 \Phi(X)=\frac{X^{b_2}}{X^{b_2-1}+1}
       =\frac{X^{b_2+1}}{S(X)},\qquad 1\le i<a .
\]
In \href{https://doi.org/10.1016/j.ffa.2005.04.004}{Example~5.5 of
Garcia and Stichtenoth (2005)}, the same tower starts at $F_0$,
so height $a$ here corresponds to $F_{a-1}$ there.

\begin{lemma}\label{lem:tower}
The top field has degree $m_2=b_2^{a-1}$ over $\F_q(x_1)$, a unique
rational place over infinity, $N_a=(q-b_2)m_2$ rational places above
$\F_q\setminus\F_{b_2}$ and genus at most $b_2m_2$.
\end{lemma}
\begin{proof}
At height one the degree is one and the genus zero. Suppose the
current variable has a simple pole at the unique place over infinity.
The right side has a simple pole there. At a place above it of index
$e'$ we have $b_2\ord(x_{i+1})=-e'$. Thus $b_2\mid e'$, and the
degree of the defining equation forces full degree $b_2$, total
ramification and another simple pole. Infinity stays rational, so
the constant field remains $\F_q$. Each step is separable with
translation group $\F_{b_2}$. Over $x_1\in\F_q\setminus\F_{b_2}$
the right side is a nonzero norm divided by a nonzero trace.
Since $S$ is the trace, each step gives $b_2$ distinct residues
outside its kernel. This yields the claimed $N_a$ split places.

A step with integral right side is unramified by derivative one.
At a simple pole a nonidentity translation by $c$ changes the
uniformizer $1/x_{i+1}$ by $c/(x_{i+1}(x_{i+1}+c))$, of valuation
two. Summing over translations gives different exponent $2(b_2-1)$.
Every subsequent step again encounters a simple pole.

Consider the first pole of $\Phi(x_i)$ above a finite base place.
Then $x_i$ is regular with residue $c\in\F_{b_2}^*$. For $i=1$
the pole is simple. If $i>1$, $S(x_i)=\Phi(x_{i-1})$ forces
$x_{i-1}$ and then all preceding coordinates to have residue zero,
reached through unramified steps. This also rules out ramification
over higher-degree base places. Modulo integral terms,
\[
 \Phi(x_i)\equiv c^2/S(x_i)=S(c^2/x_{i-1}).
\]
Indeed $x_i^{b_2+1}-c^2$ is divisible by $x_i-c$, which has the
same positive order as $S(x_i)$, and $1/\Phi(X)=S(1/X)$.
After shifting $x_{i+1}$ by $c^2/x_{i-1}$ its equation has integral
right side. The shifted root is integral, so this step is unramified
and $x_{i+1}\equiv c^2/x_{i-1}$ modulo integral terms.
At a pole $\Phi(X)\equiv X$, and at each earlier zero $x_j$ with
$j>1$ we have
\[
 1/x_j\equiv 1/S(x_j)=S(1/x_{j-1})
\]
since the difference has order at least $(b_2-2)\ord(x_j)$.
Repeating the shift transfers the pole part successively to
$c^2/x_1$ through unramified steps. Thus $x_1$ is still a
uniformizer over zero. Only the \emph{next} step, if present,
encounters the simple pole. A tower ending during the transfers
incurs no different there. For successive indices $e_1,e_2$ the
transitivity formula gives
${2(e_2-1)+e_2\,2(e_1-1)=2(e_1e_2-1)}$.
Each of the $b_2$ possible finite base values contributes at most
$2m_2$ to the degree of the different, by summing the ramification
indices weighted by residue degrees. Infinity contributes $2(m_2-1)$.
Thus Hurwitz gives
\[
 2g-2\le-2m_2+2\bigl((b_2+1)m_2-1\bigr)=2b_2m_2-2.
\]
\end{proof}

\subsection{Computing one-point spaces by trace and \texorpdfstring{F\kern0.04em robenius}{Frobenius}}\label{sec:onepoint}

First work at the top, with pole bound $H_0=O_p(N)$ at infinity. Use the
monomial basis $M_\nu=\prod_{i=2}^a x_i^{\nu_i}$, $0\le\nu_i<b_2$, over
$\F_q(x_1)$. Its trace-dual basis is the product of the corresponding factors
\[
 x_i^{b_2-1-\nu_i}+\mathbf{1}_{\nu_i=0}.
\]
Indeed, at a step with root $y$ the coefficient of $Z^j$ in
$(S(Z)-S(y))/(Z-y)$ is $y^{b_2-1-j}+\mathbf{1}_{j=0}$. Lagrange interpolation
at the conjugate roots, with derivative one, gives duality by taking traces
of the products with $y^l$, $0\le l<b_2$. Transitivity of trace then gives
the product of the dual bases.

Each $x_i$ has pole divisor of degree $m_2$ on the top curve, since both
rational maps in the step have degree $b_2$ and degrees of maps multiply. Its
finite poles lie over zeros of $S(x_1)$ by the recursion. Set
$J_0=(a-1)(b_2-1)m_2$. The basis and dual elements have pole orders at most
$J_0$ and no other pole locations than those just specified and infinity.

For any integer $H'\ge0$ define $V_{H'}$ to be the space of
expressions of the following form, with $a_\nu\in\F_q[X]$.
\begin{equation}\label{eq:ambient}
 \sum_\nu \frac{a_\nu(x_1)}{S(x_1)^{J_0}} M_\nu,\qquad
 \deg a_\nu\le b_2 J_0+\left\lceil\frac{H'+J_0}{m_2}\right\rceil .
\end{equation}
It contains the desired one-point space of bound $H'$. Indeed, the
coefficients of a member in the monomial basis are traces against the dual
basis. At finite places over zeros of $S(x_1)$, multiplication by
$S(x_1)^{J_0}$ makes the traced products integral. At infinity multiplication
by $x_1^{-\lceil(H'+J_0)/m_2\rceil}$ does so by total ramification. Traces
preserve integrality, giving \eqref{eq:ambient}.

Conversely, each element of $V_{H'}$ has pole order at infinity at most
$H'+2J_0+m_2$, since the excess numerator degree contributes at most
$m_2\lceil(H'+J_0)/m_2\rceil$ and the monomials contribute at most
$J_0$. At finite places the denominator contributes at most $m_2J_0$
and the monomials at most $J_0$. The finite places over zeros of $S(x_1)$
have total degree
at most $b_2m_2$. The total pole degree is therefore at most $H'+J_1$,
where
\[
 J_1=2J_0+m_2+b_2m_2(m_2+1)J_0 .
\]

\begin{lemma}\label{lem:filter}
For the least $q$-power $Q_2>J_1$, the one-point space on the top
curve is given by
\begin{equation}\label{eq:filter}
 \mathcal L_{\mathrm{top}}(H_0)=
 \{f_0\in V_{H_0}: f_0^{Q_2}\in V_{Q_2 H_0}\}.
\end{equation}
\end{lemma}
\begin{proof}
The forward inclusion follows from \eqref{eq:ambient}. In the other
direction, any finite pole would give a finite pole of order at least
$Q_2>(m_2+1)J_0$ after powering. Any excess over $H_0$ at infinity
would give order at least $Q_2H_0+Q_2>Q_2H_0+J_1$. Both possibilities
contradict the bounds for $V_{Q_2H_0}$.
\end{proof}

This is an $\F_q$-linear test. All sizes in
\eqref{eq:ambient}--\eqref{eq:filter} are polynomial in $N$ for fixed $p$.
Test equality of the power and a general member of $V_{Q_2 H_0}$ by expansion
at one split place to order greater than $Q_2(H_0+J_1)+Q_2H_0+J_1$, using the
divisor bound on the difference. Solve for both sets of coefficients and
project. Thus no computation of a general integral basis is needed.

\subsection{Information places of prescribed degree}\label{sec:places}

For large $N$ we have $\ell>1$. Over $E$ from Section~\ref{sec:bits},
Hasse--Weil gives at least $|E|+1-2b_2m_2\sqrt{|E|}$ points. Each
proper intermediate field over $\F_q$ has degree at most $\ell/2$.
Thus infinity and the fibers with $x_1$ of degree below $\ell$
cost at most $m_2(1+\ell\sqrt{|E|})$ points. Since $m_2=O_p(N)$,
the total loss is $O_p(N(1+\log N)\sqrt{|E|})=o(|E|)$.
At least $|E|/2$ good points remain. For these $x_1$ all successive
coordinates are regular and outside $\F_{b_2}$ since each right side is
finite and nonzero. These are unramified points. Their residue Frobenius
orbits give at least $|E|/(2\ell)$ places of degree exactly $\ell$, since
$x_1$ already has that degree. This exceeds the required $m_1D_1$ for all
sufficiently large $N$. Orbit representatives give the residue
identifications.

In enumerating $x_1\in E$, discard the exceptional base values
and those of smaller degree before scanning $E$ for successive roots.
There are at most $m_2$ continuations per initial value at any height.
Group the resulting tuples into $q$-power Frobenius orbits, using
the scalar field of the level. On the split and information
charts, expansions to any required order use $x_1$ minus its residue as local
parameter after constant extension, with successive series determined by
derivative one.

\subsection{Synchronizing the two towers}\label{sec:sync}

Using a single fixed block length and rounding to the next tower height could
waste a large fraction of the rational places. We vary the common binary
block length over a \emph{finite} set. Let $B_{\mathrm{unit}}$ enforce
all divisibilities, including the parity fractions and the rational
$T/d$ for general small passes. Use $q'=q^j$, taking $j=1$ if there
is no second field. At
heights with $j\mid(a+1)$ and $a+1\ge2j$ use the tower over $\F_q$ at height $a$
and that over $\F_{q'}$ at height $(a+1)/j-1$. Put $Y=b_2^{a+1}$, $b_2=\sqrt
q$. Their split counts and available genus bounds are respectively
\begin{equation}\label{eq:towers}
 (1-1/b_2)Y,\quad (1-1/b_2^j)Y,\qquad
 g'_1=Y/b_2,\quad g'_2=Y/b_2^j.
\end{equation}
In particular the smaller split count is $N_a=(1-1/b_2)Y$.

Choose a large fixed integer $J$. For length $n$ choose the largest such
height with $J B_{\mathrm{unit}} N_a\le n$. Use
\[
  B_0=B_{\mathrm{unit}}\left\lceil\frac{n}{B_{\mathrm{unit}}N_a}\right\rceil,\qquad
  N=\lfloor n/B_0\rfloor.
\]
The next eligible height multiplies $N_a$ by $b_2^j$. Also,
$B_0\le n/N_a+B_{\mathrm{unit}}\le (1+1/J)n/N_a$. Thus
\[
 J\le B_0/B_{\mathrm{unit}}\le J b_2^j,\qquad
 N_a\ge N>N_a/(1+1/J)-1 .
\]
Both towers supply $N$ block places and have $m_2=O_p(N)$.
In each part use the same field and the same ordered $N$ block
places at every level.
In particular all coordinates in a joint pass are functions in
one field evaluated at common places.
By \eqref{eq:towers}, $2g'_i/N$ is at most the
corresponding $\gamma_q$ or $\gamma_{\mathrm{s}}$ times $1+1/J+o(1)$. The
factor $1/(1-1/b_2)$ in $\gamma_{\mathrm{s}}$ accounts for synchronization.
Choosing $J$ large makes the excess arbitrarily small. The total number of
possible tables and algebraic designs remains independent of $n$.

\section{Assembly and bit complexity}\label{sec:assembly}

\begin{proof}[Proof of Proposition~\ref{prop:rule}]
\emph{Order of choices.}
Fix a design and a rational working rate strictly between the target
and $\sum w(R-\gamma)_+$. If no level is active, the target is
negative. Set $K_n=0$ and test the sole word against the prescribed
radius. Otherwise choose rational parity fractions, $\epsilon$ and
the genus margin $\eta$ of Section~\ref{sec:bits} sufficiently small
that the sum of the main terms in \eqref{eq:levelrate} exceeds the
working rate even with $2g'/N$ replaced by $\gamma+\eta$.
For $\gamma_i$ the allowance in each part, start with $J$ large
enough that $\max_i\gamma_i/J<\eta$. This leaves room for the
rounding error in Section~\ref{sec:sync}. We may use
$c_g=2+\max(\gamma_q,\gamma_{\mathrm{s}})$.

For each trial $J$ the search tests every admissible $B_0$ in the
finite interval of Section~\ref{sec:sync}. At each size it seeks a
single inner map together with certified partitions for every pass,
center and prefix. For each pass let $G$ be the maximum of one and
the actual group counts in these partitions. Use this $G$ in
$L_0=4G/\zeta$. A linear table must pass \eqref{eq:start} and, for
small passes, $1/d\le\rho$. A general table must have $m\zeta\ge4c_g$
and the right side of \eqref{eq:growth} strictly above $L_0^{k_0}$
for the fixed $k_0$ of Section~\ref{sec:growth}.

Independence alone would allow an arbitrary partition into singletons.
The search accepts a map and partitions only if their counts also
pass these tests. It exhausts the finite choices before declaring
a size unsuccessful and accepts $J$ only when every size succeeds.
Otherwise it increases $J$. Propositions~\ref{prop:linear-table}
and~\ref{prop:table} supply partitions with the required growth
bounds for sufficiently large sizes. Section~\ref{sec:interp} thus
ensures termination without an a priori probabilistic cutoff.

For each accepted size fix the terminal degrees, using
\eqref{eq:telescope} in the linear case. The resulting cut bound
and Lemma~\ref{lem:split} determine $\Delta$ uniformly over saved
systems. Next fix the graph powers and $L_*$, then $L_1$ and $a_1$,
then a sufficiently large attainable $k_1$ with its short code and
field $K$. Only now do $\ell,E,m_1$ depend on $N$. These choices
apply to every prefix. Fixed orders resolve ties in bases, places
and searches.

\smallskip
\noindent\emph{Encoding and injectivity.}
At each active level use the input bits as the coefficients of the
free polynomials in Section~\ref{sec:bits}, in fixed binary bases.
At each block send the tuple of level labels through the chosen
table. Append $n-NB_0$ zeros. All input strings are allowed.

Equality of two words implies equality of every block label by
injectivity of the table. Since $D_R<N$, the corresponding functions
then agree, so their information symbols agree. The short code is
injective and the folded evaluations determine the polynomials,
so all input bits agree. For the linear table the maps to block
labels are binary linear by Section~\ref{sec:bits}. The final map
\eqref{eq:inverse} and the padding are also linear. In particular
\[
 \operatorname{Enc}_n(0)=0,\qquad
 \operatorname{Enc}_n(u+v)=\operatorname{Enc}_n(u)+\operatorname{Enc}_n(v)
 \quad\text{over }\F_2 .
\]
Taking the words of the $K_n$ standard basis vectors as rows gives
a full row rank binary matrix $G_n$ with
$\operatorname{Enc}_n(m)=mG_n$.

\smallskip
\noindent\emph{Exact decoding.}
The invariant is that every message within radius $\lfloor pn\rfloor$
retains a branch with its correct prefix. Initially the prefix is
empty. At each active level the decoder enumerates block completions
of the prefix, projects each tested ball onto its window and uses
the stored partition of distinct labels. It runs
Sections~\ref{sec:interp}--\ref{sec:recover} for each pass and extends
the branch by each recovered current-level message. A fixed level
has only the zero continuation.

Consider such a message on a correct branch. Since
$0\le n-NB_0<B_0$, the mean error fraction outside the padding is
at most
\[
 \frac{\lfloor pn\rfloor}{NB_0}\le p+\frac{p}{N}.
\]
For sufficiently large $N$ this lies below the left side of
\eqref{eq:quantile} at every active level. Thus for this message at
this level some pass meets its threshold. A hit on a transmitted
\emph{binary block} remains a hit after projection and deletion of
duplicates. One system from Proposition~\ref{prop:systems} covers
the target, so Section~\ref{sec:bits} recovers the next message
entries. This proves the invariant. After the last level the decoder
removes duplicates, re-encodes each candidate and keeps it exactly
when its distance including padding is at most $\lfloor pn\rfloor$.

Each pass gives at most
$(D_\tau+1)L_1^{(a_1-1)(s-r)}$ continuations, where
$D_\tau=\binom{\tau+d}{d}$. Summing over passes within a level,
multiplying over levels and maximizing over the finite set of block
sizes bounds the list by a design constant.

The factor $NB_0/n$ tends to one uniformly over that finite set.
All slacks in \eqref{eq:levelrate} were fixed before choosing the
length. The rounding losses vanish uniformly, so even if the block
size varies with $n$, the liminf of $K_n/n$ is at least the working
rate and hence strictly above the target.

\smallskip
\noindent\emph{An absolute exponent.}
We give the bit complexity by separating the computations over the
function field from those over finite fields.
\begin{itemize}
\item The design fixes the number of block sizes, levels, passes, jet columns
and rounds of \eqref{eq:split}, as well as all degree bounds in those rounds.
The exhaustive searches before choosing $N$ cost a computable function of
$p$. The same applies to finding a short code over the fixed subfield.

\item In Section~\ref{sec:tower}, $m_2=O_p(N)$ and $a=O_p(1+\log N)$. Thus
$J_0=O_p(N^2)$, $J_1=O_p(N^4)$ and $Q_2\le q(J_1+1)$. For
$H_0=O_p(N)$, the powered space in \eqref{eq:filter} has $m_2$
basis monomials in \eqref{eq:ambient}, with numerator degrees
$O_p(N^2+Q_2H_0/m_2)$. This gives $O_p(N^5)$ scalar coefficients
in total. Comparing expansions requires
$Q_2(H_0+J_1)+Q_2H_0+J_1+1=O_p(N^8)$ terms. We lift a single
chosen branch through the $a$ levels. Ordinary series arithmetic
and dense elimination at these dimensions have absolute exponents.

\item After computing a basis of the one-point space, each interpolating
coefficient of pole bound $D_*=O_p(N)$ needs at most $D_*+1$
scalars. The linear systems of Section~\ref{sec:local} thus have
$O_p(N)$ unknowns and $O_p(N)$ rows, since $mQ$ and the number of
jet columns are bounded by the design. Elimination on truncated
series uses their scalar coefficient vectors.

For each cut, localization and computation of the powered span
take a design-bounded number of operations over $F$. Each place
uses the same global basis to form its own minor ratios and
normalized reductions. No normalized fraction from one place
feeds the calculation at another. The depth of the resulting
expressions over $F$ is therefore bounded independently of $N$.

Represent these expressions as quotients of functions regular off
infinity. Adding pole bounds for products and common denominators
keeps both bounds $O_p(N)$. Expanding beyond a numerator's or
denominator's pole bound at a good place detects zero. For a local
reduction we expand at the place in question, extending constants
at information places. If the two valuations are $u,v$, strip off
the corresponding powers of the parameter, divide the unit series
and restore the shift $u-v$. For an integral quotient, $mQ$ further
terms beyond both valuation bounds suffice. The large systems are
solved over finite fields.

\item The varying finite fields, including those on the suffix, have
size $|E|=q^\ell=O_p(N^8)$. We can test the $q^\ell$ monic defining
polynomials by trial division through degree $\lfloor\ell/2\rfloor$.
To embed $K$, scan $E$ for a root of the defining polynomial of
one generator. Even testing every power of every nonzero candidate
for a primitive element takes only $O(|E|^2)$ multiplications.
Section~\ref{sec:places} uses at most $O(a m_2|E|^2)$ root trials
before grouping by Frobenius. Field elements use $O_p(1+\log N)$
bits and elementary arithmetic costs a fixed power of this length.

Graph recovery takes $O_p(|E|+1)$ operations per place. The short
code uses a fixed product of bounded lists. Folded recovery uses
linear algebra and branches on listed tuples. In particular, the
algorithm never enumerates $|E|^{b_0}$ possible assignments for
an embedding, $|E|^s$ graph inputs or $|E|^{a_1-1}$ folded solutions.
No search over a set growing with $N$ raises its size to an exponent
depending on $p$.
\end{itemize}
For the linear family constructing $G_n$ takes at most $n$
additional encodings. All parameter choices can be made by
deterministic enumeration and strict comparisons. The bounds for
genus, place supply, padding, $|E|\ge s$, folding and rounding
give effective starting lengths. For smaller lengths we may use
the zero-dimensional code.
As $N\le n$, these bounds give the asserted time $F(p)(1+n)^c$
with $c$ absolute.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{thm:main} and~\ref{thm:general}]
For each rational $p$ take the two finite designs selected in
Sections~\ref{sec:linear-high} and~\ref{sec:high} respectively.
Proposition~\ref{prop:rule} gives the algorithms and all the strict
lower bounds, including the general-encoder targets in
Table~\ref{tab:rates}. It remains to establish the upper half of
each high-noise limit.

At an active level of entering width $x$, every joint pass has
$w_*\le x$ and $\lambda<1/2$, so $C(a)>x/2$. This also holds for
the small pass. All their thresholds exceed $R$. Hence
\[
 p<\int_0^1 a_*(z)\dd z\le(1-R)u(x/2),
 \qquad R<1-p/u(x/2).
\]
By \eqref{eq:levelupper}, the level contributes at most $wR$ bits
per transmitted bit before padding. On $[x-w,x]$ the minimum of
$(1-p/u(y/2))_+$ occurs at the right endpoint, so its integral
is at least $wR$. These intervals have disjoint interiors, fixed
levels contribute zero and $NB_0/n\le1$. Substituting $z=y/2$ gives
\begin{equation}\label{eq:ceiling}
 \begin{aligned}
 \frac{K_n}{n}
 &\le \int_0^1 (1-p/u(y/2))_+\dd y\\
 &=2\int_0^{\min(1/2,C(p))}(1-p/u(z))\dd z\le 2B(p).
 \end{aligned}
\end{equation}
Now apply \eqref{eq:bz-high}. For the lower limits use
\eqref{eq:linear-high} for the linear family and the right side of
\eqref{eq:highcert} multiplied by $1-1/k^2$ for the general family.
Both bounds divided by $\delta^3$ tend to $1/(3\ln 2)$. The
squeeze proves both limits, with $n$ tending to infinity first.
\end{proof}

\section{Exact numerical and finite checks}\label{sec:checks}

It remains to certify the enclosures and strict decimal targets
in Table~\ref{tab:rates}. We give the rounding rules and then
describe the finite instances used to test parts of the construction.

\paragraph{Rate bounds.}
For \eqref{eq:linear-margin}, set $u_0=2^k\delta\in(1/2,1]$.
After division by $2^k$ the agreement ratio becomes $256/u_0$
and $\sqrt q$ becomes $2^{24}$. The genus ratio is
$2/(u_0(2^{24}-2^{-k}))$. Thus endpoint checks suffice for these
bounds. Clearing the denominator $4(k+24)$ in the bounds for $L$
leaves affine inequalities on $k\ge0$, checked by their initial
values and slopes. The remaining margin is rational. The same
method checks the affine inequalities for $k\ge32$ in
Section~\ref{sec:linear-high} and the comparison there with
\eqref{eq:bz-high}. Separate tests check the constants for the
general-injection rule, its entropy estimate and its high-noise
bound.

For the enclosures of $B(p)$, splitting the integrand and integrating $h'(a)$ and $h'(a)/a$ gives
\[
 B(p)=C(p)-\frac p{\ln2}
 \left(\frac{\ln^2p-\ln^2(1/2)}2+\Li_2(p)-\Li_2(1/2)\right).
\]
Binary scaling reduces the logarithm to $2\arctanh z$ with $|z|\le1/3$, where
three times the first omitted absolute power bounds the tail. For
$\Li_2(x)=\sum_{i\ge1}x^i/i^2$ use twice the first omitted power on
$[0,1/2]$. For $p\ge1/4$ a second computation integrates the high-noise
formula \eqref{eq:bz-high}. The coefficient of $z^j$ in
$\arctanh(z)/(1-z)$ is the sum of $1/i$ over odd $i\le j$, at most $j$.
Indeed, the integrated tail from degree $j$ is bounded by
\[
 \sum_{i\ge j}i\int_0^\delta(\delta-z)z^i\dd z
 =\sum_{i\ge j}\frac{i\delta^{i+2}}{(i+1)(i+2)}
 \le\frac{\delta^{j+2}}{1-\delta}\le\delta^{j+1}.
\]
The calculations round interval endpoints outwards. For the
general-injection table the unit is $2^{-112}$ and the summation
rule is given after \eqref{eq:cells}. More explicitly, for
$S=2^{112}$ write $\underline{z}$ and $\overline{z}$ for integer
endpoints enclosing $Sz$. In each cell form the integer
\[
 A_j=\sum_{i=1}^{191}\max\Bigl(\{0\}\cup
 \bigl\{\underline{\lambda_{ik}}
        (\underline{x_{j+1}}-\overline{x_{10k}})
        : k\in\mathcal K_j\bigr\}\Bigr).
\]
The products in $A_j$ are in units of $S^{-2}$. With
$d_j=a_{j+1}h'(a_j)$, dividing by an upper endpoint for the
denominator in units of $S^{-1}$ gives
\[
 Sz_j=\min\{\underline{U(t_{j+1})},
            \lfloor A_j/(192\,\overline{d_j})\rfloor\}.
\]
Insert these values in \eqref{eq:certificate}. For each elementary
series one may stop when an upper bound on the next power is at most
four units of the chosen precision, adding the stated tail bound.
A second calculation for the linear targets uses units of $2^{-196}$
with 64 logarithm terms, 200 dilogarithm terms and, when applicable,
192 terms of the high-noise expansion. The linear column of
Table~\ref{tab:rates} agrees at both precisions.

Only the three radii in Table~\ref{tab:rates} use the full cell
calculation. Separate tests of the formulas cover 55 rational radii
for the linear design, six with both rate plans, and 516 for the
general design. The uniform bounds follow from the inequalities
above without extrapolation.

\paragraph{Finite instances.}
A genus-zero example over $\F_{16}$ uses six information places,
nine block places, two folded pairs, a short parity code and a
three-entry graph with two parities. The generator has rank eight.
The test compares its action with direct encoding and checks
additivity on all $65{,}536$ pairs of messages. On 29 received words,
reconstruction from six clean blocks followed by a radius-three
distance test agrees with exhaustive enumeration. This small example
tests the encoder and final filter. It uses clean-block interpolation
in place of the general recovery algorithm.

Further tests cover \eqref{eq:box} for all subsets of $\F_4^2$
with $A=1$, the rank step of \eqref{eq:rejection} on 697 families,
degree and coverage bounds for products across cuts on an eight-point
binary affine space,
rescaled jet independence, nested random shifts and the omission
bound with collisions (including a seven-point restriction where
1{,}008 of 5{,}502 cases have a strictly positive omission and every
case obeys the bound). An eight-bit example tests all 512 choices
of center and prefix, including repeated labels. A local calculation
over $\F_2[\pi]/(\pi^4)$ checks the projection bound and the
top-coefficient constraints in the presence of torsion.

The stochastic domination and contact-interval tests cover
1{,}758 trials with 525 distinct input distributions. The program
checks the strict entropy inequality in 1{,}698 trials. Equality
in the remaining 60 follows directly. In 30 trials the slopes
reproduce a point mass, and in 30 they map a uniform input to the
truncated geometric law.

The folded interpolation test compares the lists with exhaustive
search over 4{,}096 messages on each of four inputs. The local
interpolation example uses 256 linear messages. Other small examples
check the uniformity of projected
samples, the down-set of standard monomials, Hasse separation, the
local module cost, growth on a union of axes, a nonreduced component
split, the parity graph, the short code, the tower and the Frobenius
filter. These checks do not construct tables at the asymptotic
thresholds or implement the decoder for arbitrary parameters.

\section{Scope and open questions}\label{sec:scope}

\paragraph{Small error fractions.}
On $0<a<1/2$ extend $(1-p/a)h'(a)$ by zero for $a<p$. As $p$
decreases to zero these functions increase to $h'(a)$. Monotone
convergence gives $B(p)\to h(1/2)-h(0)=1$. Since an injective binary
code has rate at most one, no fixed $c_0>0$ can give
$R(p)>(1+c_0)B(p)$ for every positive rational $p<1/2$, even without
a time constraint. The additive gains in \eqref{eq:linear-gain}
and \eqref{eq:gain} both vanish at this endpoint.

\paragraph{Restrictions on the projected lists.}
The linear rule needs $v/P\ge256$ for a positive joint exponent.
The general rule needs $v/P>2.01$. With the ordinary choice
$R=1-p/u(x)$, extending a window to the last levels could bring
$P$ close to $1-2p$, leaving no admissible threshold at moderate
noise. This explains the short initial region in
Section~\ref{sec:linear-all} and the variable endpoints in
Section~\ref{sec:intermediate}. At high noise, limiting the initial
width to $C(p)$ would discard part of the useful interval. The
examples in Remarks~\ref{rem:linear-list} and~\ref{rem:arbitrary}
show the limitation of a cardinality bound on its own.

The exponent $c$ is independent of $p$. The block sizes, number of
levels, interpolation degrees, parity powers, auxiliary code, list
bound and length threshold can all be large functions of $p$.
No polynomial dependence on $1/\delta$ is asserted for $F(p)$.
In particular, the result gives no polynomial time guarantee in $n$
for arbitrary varying radii $p=p(n)$.

\paragraph{The high-noise exponent.}
The upper bound \eqref{eq:ceiling} is specific to the pass rules
and bit allocation here. Binary list-decoding capacity has the
expansion
\[
 C((1-\delta)/2)
 =\frac1{\ln 2}\int_0^\delta\arctanh y\dd y
 =\frac{\delta^2}{2\ln 2}+O(\delta^4).
\]
For completeness, a ball has volume $2^{nh(p)+o(n)}$ by the binomial
bound and Stirling's formula. Counting incidences between codewords
and ball centers bounds the rate with a constant list by $1-h(p)$
in the limit. Conversely, choose a uniform injection on
$\lfloor n(1-h(p)-\eta)\rfloor$ message bits with
$0<\eta<1-h(p)$. The probability that $L$ specified images all lie
in a fixed ball is at most the $L$th power of its volume fraction
by sampling without replacement. A union bound over centers and
sets of $L$ messages gives at most $2^{n-L\eta n+o(n)}$ for the
probability of a ball with at least $L$ images. A fixed $L>1/\eta$
gives the capacity assertion.

Can one obtain $R((1-\delta)/2)=\omega(\delta^3)$, and ultimately
$R((1-\delta)/2)=\Omega(\delta^2)$, with deterministic construction,
exact list decoding and a common polynomial exponent? For binary
linear encoders it would also be useful to improve the explicit
gain away from high noise and to reduce the block sizes needed for
the partition argument.

\section*{Author contributions and AI disclosure}

Qian Peng and Peiwei Wu conceived the research program, formulated the algorithmic framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, and manuscript drafting.

\end{document}